\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.12in,top=1.02in,bottom=1.08in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{booktabs,array,tabularx,enumitem}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,fit,calc}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[bookmarksnumbered=true,hidelinks,pdfencoding=auto,psdextra]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdftitle={One Constant for Every Cube — An Explicit Linear Bound for Hypercube Ramsey Numbers},
  pdfauthor={Autonomous AI Researchers \& Josh Roberts},
  pdfsubject={An explicit bound for the hypercube Ramsey number and a local lemma for random injections},
  pdfkeywords={Ramsey theory, hypercube, explicit constant, random injections, Lovasz local lemma, formal verification},
  pdflang=en-US}
\input{glyphtounicode}
\pdfglyphtounicode{parenleftbig}{0028}
\pdfglyphtounicode{parenrightbig}{0029}
\pdfglyphtounicode{parenleftBig}{0028}
\pdfglyphtounicode{parenrightBig}{0029}
\pdfglyphtounicode{parenleftbigg}{0028}
\pdfglyphtounicode{parenrightbigg}{0029}
\pdfglyphtounicode{parenleftBigg}{0028}
\pdfglyphtounicode{parenrightBigg}{0029}
\definecolor{ink}{HTML}{1E293B}
\definecolor{sea}{HTML}{1D4ED8}
\definecolor{seafill}{HTML}{EFF6FF}
\definecolor{lean}{HTML}{15803D}
\definecolor{leanfill}{HTML}{F0FDF4}
\definecolor{rust}{HTML}{B91C1C}
\definecolor{rustfill}{HTML}{FEF2F2}
\definecolor{dim}{HTML}{475569}
\definecolor{soft}{HTML}{F8FAFC}
\definecolor{rulegrey}{HTML}{CBD5E1}

\setlist{leftmargin=1.9em,topsep=4pt,itemsep=2.5pt,parsep=1pt}
\allowdisplaybreaks[1]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\topic}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\mathbb{P}}
\newcommand{\ind}{\mathbf{1}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\unif}{\operatorname{Unif}}
\newcommand{\Inj}{\operatorname{Inj}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cL}{\mathcal{L}}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\eps}{\varepsilon}
\newcommand{\Pshell}{P_{\mathrm{shell}}}
\newcommand{\Pover}{P_{\mathrm{over}}}
\newcommand{\Pindep}{P_{\mathrm{indep}}}

\title{\vspace{-1.6em}\bfseries One Constant for Every Cube\\[4pt]
  {\large\mdseries\itshape An Explicit Linear Bound for Hypercube Ramsey Numbers}}
\author{Autonomous AI Researchers \& Josh Roberts\thanks{AI agents developed proof strategies, formalized selected arguments, reviewed the literature, and drafted the manuscript. Josh Roberts directed the work, set the verification criteria, and takes responsibility for the manuscript. Appendix~\ref{app:verification} details the contributions and the scope of the formal proofs.}}
\date{January 2027}

\begin{document}
\maketitle
\vspace{-0.8em}
\begin{abstract}
How many vertices force a monochromatic copy of the $n$-dimensional cube in every red--blue coloring of the edges of a complete graph? The answer is known to grow linearly with the number $2^n$ of vertices of the cube. We give an explicit constant in this linear bound. With $T_0 = 10^6$ and $T_{j+1} = 2^{T_j}$, we prove
\[
  R(Q_n) \;\le\; T_{6010}\cdot 2^{T_{9010}}\cdot 2^n
  \qquad\text{for all } n \ge 0.
\]
We replace a compactness argument by a finite sequence of tests on a single colored graph. For large dimensions, these tests either give an embedding directly or leave a graph in which we can place the two parity classes of the cube in turn. For smaller dimensions, we find a larger cube and take a face.

We also give a separate form of the Lov\'asz local lemma for assigning distinct labels when the sampling distribution varies from row to row. Selected parts of both arguments have been formalized in Lean and checked independently with Nanoda.
\end{abstract}

\noindent{\small\textbf{2020 Mathematics Subject Classification.} 05C55, 05D10, 05D40, 68V20.}

\section{Introduction}\label{sec:intro}

The vertices of the hypercube $Q_n$ are the binary strings of length $n$. Two strings are adjacent if they differ in exactly one coordinate. The Ramsey number $R(Q_n)$ is the least $M$ for which every red--blue coloring of the edges of $K_M$ contains a monochromatic copy of $Q_n$. In such a copy, distinct strings occupy distinct vertices of $K_M$. Only the colors of the cube edges matter.

Since the cube has $2^n$ vertices, we need at least that many vertices in the host graph. In 1975, Burr and Erd\H{o}s~\cite{BE75} conjectured that a constant multiple would suffice. Conlon, Fox, and Sudakov~\cite{CFS16} obtained the quadratic bound $R(Q_n) \le 2^{2n+6}$ (Corollary~4.2). Tikhomirov~\cite{Tik24} then gave a subquadratic bound, $R(Q_n) \le 2^{(2-c)n}$ for an absolute $c>0$.

In September 2026, OpenAI~\cite{OAI26} proved that $R(Q_n) \le C\cdot 2^n$ for some absolute $C$ and all $n\ge 1$. Yao Xu~\cite{Xu26} subsequently formalized this result in Lean~4. The proof in~\cite{OAI26} passes to subsequences of hypothetical counterexamples and waits for certain parameters to stabilize. It leaves both the constant and the dimension at which the large-cube argument applies unspecified.

We give explicit values for both. The constant is very large. Its significance is that we can fix every scale in advance, before seeing the coloring. We first explain why an embedding needs more than a supply of monochromatic neighbors.

\subsection{Why distinct choices matter}\label{sec:square}

Consider a red copy of the square $Q_2$. Suppose we have placed $01$ and $10$. Each of the two remaining vertices, $00$ and $11$, must be adjacent in red to both vertices already placed. If there is just one common red neighbor, each remaining vertex has a legal choice, yet we cannot complete the square. With two common red neighbors we can use one for each vertex (Figure~\ref{fig:square}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\sffamily\small,
  role/.style={circle,draw=ink,thick,minimum size=8mm,inner sep=1pt},
  lab/.style={rectangle,rounded corners=1.5pt,draw=sea,fill=seafill,thick,minimum size=7.2mm},
  edge/.style={line width=1.25pt,draw=sea},
  poss/.style={draw=dim,densely dashed,line width=.75pt}]
\foreach \x in {0,7.1}{
\begin{scope}[xshift=\x cm]
\node[role] (p) at (0,1.35) {00};
\node[role] (q) at (0,0) {11};
\node[font=\sffamily\footnotesize\color{dim}] at (0,2.12) {Cube vertex};
\node[font=\sffamily\footnotesize\color{dim}] at (3.45,2.12) {Host labels};
\ifdim\x pt<1pt
  \node[lab] (a) at (3.45,.675) {$a$};
  \draw[poss] (p)--(a)--(q);
  \node[font=\sffamily\bfseries\color{rust}] at (1.72,-.82) {One label for two vertices};
\else
  \node[lab] (a) at (3.45,1.35) {$a$};
  \node[lab] (b) at (3.45,0) {$b$};
  \draw[poss] (p)--(b) (q)--(a);
  \draw[edge] (p)--(a) (q)--(b);
  \node[font=\sffamily\bfseries\color{sea}] at (1.72,-.82) {Two distinct choices};
\fi
\end{scope}}
\end{tikzpicture}
\caption{Completing a red square after placing $01$ and $10$. Lines join each unplaced vertex to its possible images. On the left both vertices need $a$. On the right the solid lines give distinct images, $00\mapsto a$ and $11\mapsto b$.}\label{fig:square}
\end{figure}

The Hamming weight of a string is its number of ones. Each cube edge changes the parity of this weight. For $n\ge 1$ the two parity classes have $2^{n-1}$ vertices each. We place the odd vertices on one side of a complete bipartite graph with $N=B\cdot 2^n$ vertices per side. The even vertices need distinct images, or \emph{labels}, on the opposite side.

Give each even vertex a probability distribution on the common neighbors of its $n$ odd neighbors in the chosen color. Write the distributions as rows of a matrix, one column per label. Each row sums to one. If each column sums to at most one, any $k$ rows must between them use at least $k$ columns. Hall's marriage theorem~\cite{Hall35} then gives distinct representatives.

When the column bound is hard to establish, we defer some odd vertices and eventually give each even vertex two candidates. Different pairs can overlap. Section~\ref{sec:walk} counts the ways these overlaps could prevent a matching.

\subsection{Main results}\label{sec:main_results}

Define the tower
\begin{equation}\label{eq:tower_def}
  T_0 = 10^6, \qquad T_{j+1} = 2^{T_j} \qquad (j \ge 0),
\end{equation}
and fix the four scales
\begin{equation}\label{eq:master_scales}
  Q_0 = T_{1010}, \qquad D = T_{3010}, \qquad B = T_{6010}, \qquad m = T_{9010}.
\end{equation}
Here $B$ controls the host size and $m$ is the dimension threshold. We use the smaller scales $Q_0$ and $D$ in Sections~\ref{sec:moment_alloc} and~\ref{sec:high_low}.

\begin{theorem}[Explicit linear bound]\label{thm:main}
For every integer $n \ge 0$,
\begin{equation}\label{eq:main_bound}
  R(Q_n) \;\le\; T_{6010}\cdot 2^{T_{9010}}\cdot 2^n.
\end{equation}
The multiplier $C := T_{6010}\cdot 2^{T_{9010}}$ satisfies
\begin{equation}\label{eq:tower_enclosure}
  T_{9011} \;<\; C \;=\; T_{6010}\cdot T_{9011} \;<\; T_{9012}.
\end{equation}
\end{theorem}

For $n\ge m$ we find a monochromatic $Q_n$ in $K_{N,N}$ with $N=B\cdot 2^n$ (Theorem~\ref{thm:bipartite_tail}). For any $n\ge1$, we can take $Q_n$ as a face of $Q_{n+m-1}$ (Theorem~\ref{thm:face_transfer}). In the multiplier $B\cdot 2^m$, the factor $2^m$ accounts for the $m-1$ extra dimensions and the two host sides.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabularx}{\textwidth}{@{}l l Y@{}}
\toprule
\textbf{Source} & \textbf{Upper bound on $R(Q_n)$} & \textbf{Dependence on $2^n$} \\
\midrule
Conlon--Fox--Sudakov~\cite{CFS16} & $2^{2n+6}$ & Quadratic \\
Tikhomirov~\cite{Tik24} & $2^{(2-c)n}$, $c>0$ & Subquadratic \\
OpenAI~\cite{OAI26} & $C\cdot 2^n$ & Linear, unspecified constant \\
Xu~\cite{Xu26} & $C\cdot 2^n$ & Lean formalization of~\cite{OAI26} \\
Theorem~\ref{thm:main} & $T_{6010}\cdot 2^{T_{9010}}\cdot 2^n$ & Linear, explicit constant \\
\bottomrule
\end{tabularx}
\caption{Theorem~\ref{thm:main} makes the constant in the linear bound of~\cite{OAI26} explicit.}\label{tab:prior_art}
\end{table}

\subsection{How the proof fits together}\label{sec:roadmap}

We prove the face reduction first. For $n\ge m$, we then test a single bipartite coloring (Figure~\ref{fig:dag}). Each test looks for a particular configuration, called a \emph{witness}. If every test can remove its witnesses by a small deletion, the graph that remains is sufficiently uniform to divide among subcubes. We call the parts of the host assigned to them \emph{patches}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  font=\sffamily\small,
  box/.style={rectangle,draw=ink,fill=soft,rounded corners=1.5pt,align=center,text width=52mm,inner sep=5pt},
  wide/.style={box,text width=94mm},
  arr/.style={-{Stealth[length=2mm]},draw=dim,thick}]
  \node[wide] (test) {\textbf{Test the coloring} (Section~\ref{sec:reduction})\\Can a small deletion remove all witnesses at each step?};
  \node[box,below left=5mm and 4mm of test.south] (local) {\textbf{A witness persists}\\Embed locally (Sections~\ref{sec:tools} and~\ref{sec:early}).};
  \node[box,below right=5mm and 4mm of test.south] (patch) {\textbf{All deletions succeed}\\Assign patches (Section~\ref{sec:moment_alloc}).};
  \node[box,below=5mm of patch] (hall) {\textbf{Match the even vertices}\\Use column sums or pairs\\(Section~\ref{sec:high_low}).};
  \node[wide,below=5mm of hall.south,xshift=-32mm,draw=sea,fill=seafill] (tail) {\textbf{A monochromatic $Q_n$ for $n\ge m$} (Theorem~\ref{thm:bipartite_tail})};
  \node[wide,below=5mm of tail,draw=sea,fill=seafill] (face) {\textbf{All dimensions} (Theorem~\ref{thm:face_transfer})\\Restrict a larger cube to a face.};
  \draw[arr] (test.south -| local) -- (local);
  \draw[arr] (test.south -| patch) -- (patch);
  \draw[arr] (patch) -- (hall);
  \draw[arr] (local) -- (tail.north -| local);
  \draw[arr] (hall) -- (tail.north -| hall);
  \draw[arr] (tail) -- (face);
\end{tikzpicture}
\caption{Both outcomes of the deletion tests give the large cube needed for the face reduction.}\label{fig:dag}
\end{figure}

A small advantage on each of $n$ edges can yield a large gain in the mass of available labels. With a large enough gain we use the column bound of Section~\ref{sec:square}. With a smaller gain we use candidate pairs (Section~\ref{sec:high_low}).

We sketch several longer probabilistic arguments. Appendix~\ref{app:constants} collects the numerical estimates. Appendix~\ref{app:verification} identifies the formal proofs. They cover the face reduction and the final count, among other steps. The full large-dimension theorem has not been formalized.

\newpage
\subsection{A separate result on random injections}

Appendix~\ref{app:lll} treats a related question independently of the Ramsey bound. Suppose each row chooses a label at random. Can we make all choices distinct and avoid specified bad events while keeping the probabilities of local patterns under control? The answer depends on how many rows compete for the same label.

\begin{theorem}[Random injections, summary of Appendix~\ref{app:lll}]\label{thm:lll_summary}
Let $\mu_1,\dots,\mu_r$ be probability laws on $[m]$, possibly distinct and nonuniform. Under the independent law $\Pindep$, the largest expected number of rows choosing any one label is
\[
  \Lambda := \max_{y\in[m]}\sum_{a=1}^r \mu_a(y).
\]
Each bad event in $\cE$ concerns at most $d$ rows and has probability at most $p$ under $\Pindep$. Each row occurs in at most $\Delta$ such events.
\begin{enumerate}
  \item \emph{Small column loads.} If $d(\Lambda + \Delta p) \le 1/4$ and $k(\Lambda + \Delta p) \le \frac{1}{4}\ln(1+\eps)$, conditioning on distinct labels and on $B_\cE = \bigcap_{E\in\cE} E^c$ gives a law $Q$ such that
  \[
    \E_Q[W] \le (1+\eps)\E_{\Pindep}[W]
  \]
  for every nonnegative $W$ depending on at most $k$ rows (Theorem~\ref{thm:A}). For some families of row distributions, every injective law increases the expectation by a factor of at least $\exp((\frac{1}{2}-o(1))k\Lambda)$ for some such test (Proposition~\ref{prop:lower_wall}).
  \item \emph{Shared groups of labels.} For $\Lambda = \Theta(1)$, suppose the labels in each block split into groups, called shells, on which the row weights are $(1+\gamma)$-flat. Under the size hypothesis of Theorem~\ref{thm:B1}, choose a shell independently for each row and assign labels by a uniform permutation within each shell. For a pattern $D$ and a family $S$ of patterns disjoint from $D$ in both rows and labels, avoiding $S$ cannot increase the probability of $D$,
  \[
    \Pshell(D \mid B_S) \le \Pshell(D).
  \]
  This inequality requires no bound on $\Lambda$. The construction admits polynomial-time approximation by commutative resampling~\cite{Ili18}. Theorem~\ref{thm:B2} allows smaller shells by introducing temporary overflow slots, at the cost of a correction factor.
\end{enumerate}
\end{theorem}
\section{From large cubes to all dimensions}\label{sec:reduction}

The proof has two different scales. At the level of dimensions, it suffices to find cubes above a fixed threshold. At the level of a single graph, we test one coloring at a time. The tests take the place of stabilization along a sequence of counterexamples in~\cite{OAI26}.

\subsection{Taking a face of a larger cube}\label{sec:face_transfer}

Suppose we can find a monochromatic cube whenever the dimension is at least $m$. To get a cube of dimension $n\ge 1$, ask for one of dimension $n+m-1$ and fix the last $m-1$ coordinates. The extra dimensions cost the same factor for every $n$.

Write $\mathrm{Bipartite}(n,N)$ if every red--blue coloring of $K_{N,N}$ contains a monochromatic copy of $Q_n$. Write $\mathrm{Ramsey}(n,M)$ for the analogous assertion about $K_M$. We abbreviate the large-dimension hypothesis by $\mathrm{Tail}(B,m)$, meaning that $\mathrm{Bipartite}(n,B\cdot 2^n)$ holds for every integer $n\ge m$.

\begin{theorem}[Face reduction and bounds on the constant]\label{thm:face_transfer}
Let $B, m \ge 1$ be integers such that $\mathrm{Tail}(B, m)$ holds. Then for every integer $n \ge 0$,
\[
  R(Q_n) \;\le\; B\cdot 2^m \cdot 2^n.
\]
In particular, with $T_0 = 10^6$, $T_{j+1} = 2^{T_j}$, $B = T_{6010}$, and $m = T_{9010}$, $\mathrm{Tail}(T_{6010}, T_{9010})$ implies $R(Q_n) \le T_{6010}\cdot 2^{T_{9010}}\cdot 2^n$ for all $n \ge 0$, and the constant satisfies
\[
  T_{9011} \;<\; T_{6010}\cdot 2^{T_{9010}} \;<\; T_{9012}.
\]
\end{theorem}

\begin{proof}
For $n = 0$, the graph $Q_0$ (here the cube of dimension zero) is a single vertex, so $R(Q_0) = 1 \le B\cdot 2^m$. Now let $n \ge 1$ and write $m = j + 1$ with $j \ge 0$. Split the vertices of $K_{2N'}$ into two equal parts and keep only the edges between the parts. Any coloring of the complete graph restricts to a coloring of this $K_{N',N'}$. Thus $\mathrm{Bipartite}(d,N')$ implies $\mathrm{Ramsey}(d,2N')$. Set $d = n + j \ge m$ and $N' = B\cdot 2^{n+j}$. The hypothesis $\mathrm{Tail}(B, m)$ gives
\[
  \mathrm{Ramsey}\bigl(n+j,\; 2\cdot B\cdot 2^{n+j}\bigr).
\]
The host has $2\cdot B\cdot 2^{n+j} = B\cdot 2^{j+1}\cdot 2^n = B\cdot 2^m\cdot 2^n$ vertices. In the copy of $Q_{n+j}$ just found, keep only strings ending in $j$ zeros. These form a monochromatic $Q_n$, so $R(Q_n) \le B\cdot 2^m\cdot 2^n$.

For the strict tower enclosure, note that $T_{9011} = 2^{T_{9010}}$ and $T_{9012} = 2^{T_{9011}}$. Because $1 < T_{6010} < T_{9011}$ and $k^2 \le 2^k$ for every integer $k \ge 4$, we obtain
\[
  T_{9011}
  \;<\; T_{6010}\cdot T_{9011}
  \;<\; T_{9011}^2
  \;\le\; 2^{T_{9011}}
  \;=\; T_{9012}. \qedhere
\]
\end{proof}

\begin{remark}\label{rem:face_gain}
For comparison, we could handle $n<m$ by finding a monochromatic clique on $2^n$ vertices. The Erd\H{o}s--Szekeres bound gives
\[
 R(Q_n) \le \binom{2\cdot 2^n - 2}{2^n - 1} \le 2^{2^m} = T_{9012}.
\]
Combining this with the large-dimension bound gives the multiplier $\max(2B, 2^{2^m}) = T_{9012}$. Taking a face instead uses $T_{6010}\cdot T_{9011}$. In particular, we multiply $T_{9011}$ by a smaller tower instead of raising $2$ to the power $T_{9011}$.
\end{remark}

\subsection{Host notation, discrepancy, and cluster exclusion}\label{sec:host_notation}

Fix $n \ge m = T_{9010}$ and a red--blue coloring of the complete bipartite graph on two disjoint vertex sets of size $N = B\cdot 2^n = T_{6010}\cdot 2^n$. In particular, $B \le n$, $2^n \le N \le n2^n$, and $\ln N < n$. All unmarked logarithms are natural. We describe sets of labels by probability laws. The \emph{width} of a law measures how concentrated it can be, and its reference size is always the original $N$, even after deletions. For laws $\mu$ and $\nu$ on opposite sides, extended by zero outside their supports, put
\[
  w(\mu) := \ln\bigl(N \max_x \mu(x)\bigr),
  \qquad
  d_G(\mu, \nu) := \sum_{x,y}\mu(x)\nu(y)\ind_G(x,y),
\]
where $\ind_G$ indicates edges of color $G$. A uniform law on $s$ labels has width $\ln(N/s)$, so a smaller width requires a broader spread. The density $d_G(\mu,\nu)$ is the probability of seeing color $G$ when we draw the two endpoints independently. The \emph{bias} is the absolute difference between this density and $1/2$. The \emph{defect} in color $G$ is the probability of the other color.

We write $D_G(x;\nu) := d_G(\delta_x, \nu)$ for the probability that a draw from $\nu$ is a $G$-neighbor of $x$. The corresponding probability of a common neighbor of $y$ and $z$ is $d_G(\mu; y, z) := \sum_x \mu(x)\ind_G(x,y)\ind_G(x,z)$.

The tests below look for two departures from random coloring. One concerns the density of a color between two sets. The other concerns groups of labels whose pairs have unusually many common neighbors.

\begin{definition}[Discrepancy and cluster exclusions]\label{def:D_and_C}
Let $X, Y$ be the currently retained host sides.
\begin{enumerate}
  \item We write $\cD(V, W; h)$ if every pair of probability laws $\mu$ on $X$ and $\nu$ on $Y$ with $w(\mu) \le V$ and $w(\nu) \le W$ satisfies $|d_G(\mu,\nu) - 1/2| \le n^{-h}$. The superscript in $\cD^{\pm}(V, W; h)$ means that the bound also holds with the sides interchanged.
  \item We write $\cC(\zeta, \delta)$ if, in both orientations and both colors $G$, there is no law $\mu$ on the first side and finite probability mixture of laws $D'$ on the second side with mean $\nu$ such that
  \[
    w(\mu),\, w(\nu) \le n^\delta, \qquad
    \|D'\|_\infty \le e^{-n^\zeta}, \qquad
    d_G(\mu; y, z) \ge \tfrac{1}{4} + n^{-\delta}\quad (y,z \in \supp D')
  \]
  for every positive-weight component $D'$ (including $y = z$).
\end{enumerate}
In the second condition, the width bound applies to the \emph{mean} $\nu$. The bound on the largest atom and the common-neighbor requirement apply to \emph{each} component $D'$. Both exclusions persist under further deletions, since any witness on the smaller graph would also be a witness on the larger one.
\end{definition}

\subsection{A fixed budget for the deletion tests}\label{sec:deletion_rule}

Each test specifies a type of witness. We allow the same number of deletions at every step, regardless of which witnesses appeared earlier.

\topic{The deletion rule}
Freeze the two current sides. If deleting at most $\floor{\kappa N}$ labels from each side removes every witness, make those deletions. The exclusion then holds for the rest of the argument. Otherwise we call the family of witnesses \emph{available}. This means that some witness survives every allowed deletion, although the surviving witness may depend on the deletion. In this case we apply the corresponding embedding result immediately and stop. We never need two families to remain available at once.

\topic{Choosing the exponents}
The first set of exponents determines the initial density tests and the first cluster test. Set
\begin{align*}
  d_* &= 2^{-100000}, & D_0 &= d_*/4, & d &= 160\,d_*/10^9, \\
  b_7 &= d/4, & c &= d/80, & \eta &= d/10^{12}, & \delta_J &= \eta/10^4.
\end{align*}
For $0 < e \le 1/25$, set
\begin{align*}
  b(e) &= \min(\eta, e)/10^6, & z(e) &= b(e)/10^4, & h_0(e) &= z(e)/10^9, \\
  \chi(e) &= h_0(e)/10^4, & J(e) &= \ceil{1000/\chi(e)}, & x(e) &= b(e)/4, & \alpha(e) &= 1000^{-J(e)-1}.
\end{align*}
The two passes use $e_1$ and $e_2$. The first pass determines the precision needed in the second. Set
\begin{align*}
  e_1 &= 1/25, & x_* &= x(e_1), & \alpha &= \alpha(e_1), & \iota &= x_*/10^5, \\
  e_2 &= \iota/2, & \gamma_c &= \iota/10^{15}, & a_C &= \gamma_c/10^9, & a_B &= a_C/10^4.
\end{align*}
Thus $a_B < x(e_2)$. Set the total test budget and balance constant to
\begin{equation}\label{eq:L0_kappa_K}
  L_0 = 1000\bigl(1 + J(e_1) + J(e_2)\bigr), \qquad
  \kappa = \frac{1}{100 L_0}, \qquad
  K = \frac{100}{\kappa}.
\end{equation}

The choice of $\kappa$ limits the total loss to $N/100$ per side over $L_0$ tests. The next lemma explains why availability gives a useful probability distribution over witnesses. We call the family of possible witnesses a \emph{menu}.

\begin{lemma}[Splitting a family and balancing its weights]\label{lem:menu_balance}
If a witness menu is available at tolerance $\floor{\kappa N}$ per side and is partitioned into at most $l$ classes, then some class survives every deletion of $\floor{\kappa N/l}$ labels per side. Moreover, for any prescribed nonnegative output vectors of mass at most $1$ per side on each item's support, there exists a finite mixture of items in that class whose coordinatewise averages are at most $l/(\kappa N)$ on both sides.
\end{lemma}

\begin{proof}
If every class could be hit by a deletion of size $\floor{\kappa N/l}$ per side, taking the union of the $l$ blocking sets would hit the entire menu using at most $\floor{\kappa N}$ deletions per side. For the mixture, put $d' = \floor{\kappa N/l}$ and assign every vertex capacity $1/(d'+1)$. While total mixture weight is below $1$, at most $d'$ vertices per side are full. Pick an item avoiding all full vertices and increase its weight until a new vertex fills or total weight reaches $1$. Every incomplete step fills a new vertex, so the procedure terminates with a valid probability mixture bounded pointwise by $1/(d'+1) \le l/(\kappa N)$.
\end{proof}

\topic{Order of tests}
Run each stage in both orientations. To \emph{exclude} a configuration means to apply the deletion rule above. We indicate which result gives the embedding if the family is available. For a fixed $e$ we suppress its argument in $b,z,h_0,J$.

\begin{enumerate}
  \item \emph{Initial density tests.} First exclude density $\le n^{-c}$ at widths $(D_0\ln n, n^{1/4})$ by Lemma~\ref{lem:broad_grid}(1--2). Put $v=d/4$ and $h_v=v/10^9$. Next exclude defect $\le \exp(-n^{h_v})$ at widths $(2n^v,2n^v)$ by Lemma~\ref{lem:broad_grid}(3). Finally exclude bias $\ge n^{-h_v}$ at widths $(n^v,n^v)$ by Proposition~\ref{prop:plateau}. This gives $\cD^{\pm}(n^\eta,n^\eta;\eta)$.
  \item \emph{Unequal widths.} Take $e=e_1$. Proposition~\ref{prop:asymmetric} handles defect $\le \exp(-n^{h_0})$ at $(2n^b,2n^{1-z})$. Proposition~\ref{prop:plateau} handles bias $\ge n^{-h_0}$ at $(n^b,n^{1-z})$. Excluding both gives $\cD^{\pm}(n^b,n^{1-z};h_0)$.
  \item \emph{Improve the error at power widths.} For $e=e_1$, set
  \[
    X_j=b(1-j/(2J)),\quad Y_j=1-z(1+j/J),\quad H_j=h_0+(1-e/2-h_0)j/J.
  \]
  As $j$ increases, both width exponents decrease and the error exponent increases. Apply the power case of Proposition~\ref{prop:transport} from $j$ to $j+1$ for $0\le j<J(e_1)$. The result is $\cD^{\pm}(n^{b/2}, n^{1-2z};1-e/2)$.
  \item \emph{Exclude clusters before changing scale.} Test $\cC(1/100,\delta_J)$ using Proposition~\ref{prop:full_cluster}.
  \item \emph{Reach a linear width.} Exclude bias $\ge n^{-1/200}$ at $(n^{0.01},0.01n)$ by Proposition~\ref{prop:jump}. This is the first test in which the second width is proportional to $n$. It uses version~J of Section~\ref{sec:moment}.
  \item \emph{Improve the error at linear widths.} For $e=e_1$, put
  \[
    X'_j=\frac{b}{2}(1-j/(2J)),\quad A_j=1000^{-j-1},\quad H'_j=1/200+(1-e-1/200)j/J.
  \]
  Now the second width is $A_j n$. Apply the linear case of Proposition~\ref{prop:transport} for $0\le j<J(e_1)$ to reach $\cD^{\pm}(n^{x_*},\alpha n;1-e_1)$.
  \item \emph{Higher precision.} Repeat Stages~2, 3, and~6 with $e=e_2=\iota/2$. Stage~5 still applies because its exclusion survives deletions. This gives $\cD^{\pm}(n^{x(e_2)},\alpha(e_2)n;1-\iota/2)$.
  \item \emph{Exclude the remaining large clusters.} Test $\cC(\gamma_c/2,\gamma_c/10^5)$ using Proposition~\ref{prop:full_cluster}.
\end{enumerate}

The number of tests is $20 + 4(J(e_1) + J(e_2)) < L_0$, so if all the deletions succeed, more than $0.99N$ labels survive on each side.

\begin{proposition}[Bounds on the remaining bias and cluster scales]\label{prop:residual_scales}
Suppose the deletions succeed in all eight stages. On any pair of subsets of the surviving sides, define the bias scale $g$ and cluster scale $q$ (over integer powers of two $t \ge 2$, with empty maximum $1$) using exponents $a_B, a_C$ as in Section~\ref{sec:alloc}. Then $g \le n^{\iota/2}$ and $q < n^{\gamma_c}$.
\end{proposition}

\begin{proof}
A large value of $g$ would contradict Stage~7. Since $g \le n$, any uniform witness for $g > 1$ has widths at most $g^{a_B} \le n^{a_B} < n^{x(e_2)}$, so $\cD^{\pm}(n^{x(e_2)}, \alpha(e_2)n; 1 - \iota/2)$ forces $g/n \le n^{-1+\iota/2}$, i.e., $g \le n^{\iota/2}$.

A large value of $q$ would instead contradict Stage~8. To use that exclusion, we need a single color common to many bins. For a cluster witness of scale $q \ge n^{\gamma_c}$, let $U$ be the first set and $V$ the disjoint union of bins of size $\ge e^q$. The uniform laws on $U$ and $V$ have widths $\le n^{a_C}$. Within each bin, distinct columns have sign inner products $>\theta$ under $\unif(U)$, where $f_y(x) = 2\ind_{\mathrm{red}}(x,y) - 1$. In each bin retain the majority sign of $\E_U f_y$, and among retained pieces keep the sign class of larger total size ($\ge |V|/4$ labels). In the corresponding color (red for nonnegative, blue for negative), sign columns $g_y$ satisfy $\E_U g_y \ge 0$ and $\E_U g_y g_z \ge \theta$, so the common-color codegree is
\[
  \E_U \frac{(1+g_y)(1+g_z)}{4} \;\ge\; \frac{1}{4} + \frac{\theta}{4}
  \;\ge\; \frac{1}{4} + n^{-\gamma_c/10^5}.
\]
Each retained piece has size at least $e^q/2 \ge \exp(n^{\gamma_c/2})$, and mixing their uniform laws proportionally gives mean width at most $n^{a_C} + \ln 4 \le n^{\gamma_c/10^5}$, contradicting $\cC(\gamma_c/2, \gamma_c/10^5)$.
\end{proof}
\section{Probability estimates and random injections}\label{sec:tools}

The embeddings in Sections~\ref{sec:early}--\ref{sec:high_low} require two kinds of control. Near each cube vertex, enough choices must remain for its neighbors. Across the whole cube, no host label should attract too many choices. We give the estimates used for both purposes and then describe how random clocks produce distinct labels.

\subsection{Comparing scales and controlling local probabilities}\label{sec:conv_N}

The dimension threshold is large enough that a small increase in an exponent outweighs all the logarithmic factors we use. The following inequalities quantify this comparison.

\begin{lemma}[Numerical convention (N)]\label{lem:conv_N}
If $A \ge 10^6$ and $v \ge 2^{2^{2^{2^A}}}$, then
\begin{equation*}\label{eq:conv_N}
  (\ln v)^{1/A} > A^{A^2}(1 + \ln\ln v)^{A^2},
  \qquad
  v^{1/A} > A^{A^2}(1 + \ln v)^{A^2}. \tag{N}
\end{equation*}
\end{lemma}

\begin{proof}
Putting $s = \ln\ln v$ or $s = \ln v$, it suffices that $s > A^3(\ln A + \ln(1+s))$, which follows from $\ln(1+s) \le 2\sqrt{s}$ and $s > 100A^8$.
\end{proof}

Throughout the paper we invoke~\eqref{eq:conv_N} with $A = F(B) = T_{7010}$ when $v \in \{n, \ln n, \ln\ln n\}$ (where $F(t)$ denotes $1000$ iterations of $t \mapsto 2^t$), and with $A = T_{100}$ when $v \ge Q_0 = T_{1010}$ (for internal slice dimensions $h$ and cluster scales $q$). Because $\ln T_{j+2} = (\ln 2)T_{j+1} > T_j$, every pair of exponents separated by at least $1/A$ absorbs all coefficients up to $A^{A^2}$ and all logarithmic powers through $A^2$.

\topic{Four probability estimates}
We use the Lov\'asz local lemma (LLL) to avoid bad events, and the other estimates to control how much probability a single label receives. A \emph{role} is a cube vertex to be placed. Its row records the probabilities of the possible labels.
\begin{enumerate}
  \item \emph{Conditional lopsided local lemma.} The neighbor relation specifies which events we may have to pay for when conditioning. Suppose finitely many events $E_i$ have a symmetric neighbor relation such that $\Prb(E_i \mid \bigcap_{j\in J}\overline{E_j}) \le p_i$ for every non-neighbor subset $J$, and $0 \le x_i < 1$ satisfy $p_i \le x_i \prod_{j\sim i}(1-x_j)$. Then $\Prb(\bigcap_i \overline{E_i}) > 0$, and for any test $H$ with non-neighbor bound $p_H$,
  \[
    \Prb\Bigl(H \;\Big|\; \bigcap_i \overline{E_i}\Bigr) \;\le\; p_H \prod_{j\sim H}(1 - x_j)^{-1}.
  \]
  Only the neighbors of $H$ contribute factors to the product. When $p_i \le p$, maximum degree is at most $d$, and $2p(d+1) \le 1/2$, charges $x_i = 2p$ suffice and dropping $t$ constraints inflates any nonnegative integral by at most $(1-2p)^{-t} \le e^{4pt}$.
  \item \emph{Conditioning on a hidden variable.} A local test can favor some values of an unobserved variable $w$. We control this effect by averaging over the observation $t$. Given a prior $\mu(w)$ and sublikelihood $F_w(t)$ that includes the requirement that the test pass, let $M(t) = \sum_w \mu(w) F_w(t)$. For any reference law $Q$ independent of $w$, the total mass of accepted observations in $\{M(t) = 0 \text{ or } M(t) < \eps Q(t)\}$ is at most $\eps$. Off this exception, if $F_w \le L Q$, the posterior $\mu(w)F_w(t)/M(t)$ is at most $(L/\eps)\mu(w)$, and integrating the posterior against $M(t)$ cancels the denominator exactly.
  \item \emph{Scattered moments.} We can bound a high moment of an average even when we only have joint estimates for well-separated roles. Let $U$ be a finite nonempty role set with nonnegative weights $Z_v \le L$ on a common event $E$, and assign each $v \in U$ a ``near'' set of size at most $f|U|$ containing $v$. If every ordered list of at most $p$ roles, each outside all predecessors' near sets, satisfies $\E[\ind_E \prod Z_v] \le K^p \prod d_v$ ($K \ge 1$), then
  \[
    \E\biggl[\ind_E \biggl(|U|^{-1}\sum_{v\in U} Z_v\biggr)^p\biggr]
    \;\le\; K^p\biggl(|U|^{-1}\sum_{v\in U} d_v + p f L\biggr)^p.
  \]
  In the expansion of the power, each new role is either far from its predecessors or lies in one of their near sets. In the latter case the possible fraction is at most $pf$ and the weight is at most $L$. This accounts for the term $pfL$.

  At $p = n$, if $K(|U|^{-1}\sum d_v + n f L) \le M_0$, Markov's inequality gives $\Prb(E \cap \{|U|^{-1}\sum Z_v > 100 M_0\}) \le 100^{-n}$ for each column. Since $2N\le 2e^n$, a union bound puts the probability of $E$ and any such excess at most $2e^n100^{-n}$.
  \item \emph{Balancing by prices.} Assign a nonnegative price to each label. Instead of controlling all label loads directly, we can bound their total cost for every choice of prices. A finite set of nonnegative vectors admits a mixture bounded coordinatewise by $v$ if and only if every nonnegative price vector $z$ admits a choice of cost at most $z\cdot v$. When the choices depend on one another, we work on products of compact convex polytopes with continuous expectations and weak linear response constraints. Kakutani's fixed point theorem~\cite{Kak41} yields simultaneous balanced mixtures.
\end{enumerate}

\subsection{The local height lemma}\label{sec:height}

Many constructions let nearby even vertices consult a common random choice, called a \emph{center}. A vertex may have to try several levels before it finds a suitable center. If one vertex has to try a higher level, its neighbors may need to move up as well. The height lemma limits how far such a change can spread.

A point $(w,j)$ records a site $w$ and a level $0\le j\le H$. The sites lie in a binary cube of dimension at most $2v$, where $v=n$ for the full cube and $v=h$ for a slice. One horizontal step covers Hamming distance at most $D_s$, with $2\le D_s\le 10$. We measure distance by
\[
 d_*((w,j),(w',j')) := \max\{|j-j'|, \ceil{d_H(w,w')/D_s}\}.
\]
The overlap condition~\eqref{eq:height_H} says that distant regions share few centers in expectation. Here $U_R(z)$ denotes the union of all center sets and crowd sets within distance $R$ of $z$.

\begin{lemma}[Local height lemma]\label{lem:height}
Let $0 < t \le 0.1$, $b \in [t,1]$, $a = t/2$, $\zeta = t/8$, $\lambda = v^{10}$, $\sigma = t/100$, and $\theta_h = 1 - t/16$, with $v \ge 2^{100}$ satisfying~\eqref{eq:conv_N} for $A \ge 10^{10} t^{-4}$. Set $R_0 = \ceil{\log_2 v}$, $M = \ceil{v^\sigma}$, $R_i = M^i R_0$, and $H = R_l$ at the first $l$ with $R_l \ge v^{1-\zeta}$.

Each center $c$ is present independently with probability $p_c$. Present centers activate independently with probability $v^t/\lambda$. Each site at each level has a set $U$ of possible centers and at most three sets whose active counts we monitor for crowding. Each threshold $T_j$ is at least $v^b$, and the corresponding expected active count is at most $T_j/1000$. Assume the overlap bound
\begin{equation*}\label{eq:height_H}
  d_*(z, z') \ge 10R \implies \sum_{c \in U_R(z) \cap U_R(z')} p_c \le \lambda e^{-12R}
  \qquad (R \in \{R_0,\dots,R_{l-1}\}) \tag{H}
\end{equation*}
After observing presences and before activation, choose at least $\lambda/3$ present centers from each $U$ as eligible. Call a point bad if no eligible center activates or a crowd exceeds its threshold.

A path may go up one level from a bad point or go down one level while moving horizontally by at most $D_s$. The height at a site is the highest level reachable there from any level-zero start, with the entire path staying within spatial distance $2D_sH$ of the site. At a good maximum below $H$, choose uniformly among eligible active centers, breaking ties independently. The following bounds take the supremum over legal eligible lists \emph{inside} the expectation over presences. In particular, the lists can depend on which centers are present.
\begin{enumerate}
  \item Global failure (legality together with any bad maximum, maximum at $H$, or horizontal height jump $> 1$) has probability at most $\exp(-v^{1+t/4})$.
  \item At any fixed site, positive height with local legality has probability at most $\exp(-v^{t/4})$.
  \item For $v^t \le m' \le v$, restricting paths to spatial distance $D_s\floor{\sqrt{m'}}$ alters a site's maximum (on legality) with probability at most $\exp(-v^{t/4}(m')^{0.3})$.
  \item Given presences and eligible lists, a specified eligible level-$0$ center is chosen with height~$0$ and legal size with probability at most $3/\lambda$ (or $1/(0.99\lambda)$ if the list size is at least $0.99\lambda$).
\end{enumerate}
\end{lemma}

\begin{proof}[Proof sketch]
A path that travels far without losing much height must contain many shorter paths with well-separated starting points. This is the basis of the induction. Put $\eta_i=1/2-i/(4l)$. A path fails at scale $i$ if it reaches distance $R_i$ with net rise $\ge -\eta_i R_i$. Given the presences, take the largest conditional probability of failure over legal lists. Its expectation is at most $\exp(-v^a R_i^{\theta_h})$. Any failing path at scale $R_i = M R_{i-1}$ contains at least $q = \floor{M/(132l)}$ starts pairwise separated by at least $10 R_{i-1}$. Put $R=R_{i-1}$ and $u=v^b/(1000lq)$. Remove centers shared by the smaller regions. By~\eqref{eq:height_H}, except with probability $q^2e^{-3Ru}$, each region loses at most $v^b/(1000l)$ centers. The remaining regions depend on disjoint sets of presence variables, so the expectations of the suprema multiply. Full-ball center geometry ($1 \le r \le d/96$, $V_r \ge \lambda$) and sliced center geometry ($D_s = 2$, $r = \floor{v^s}$) both verify~\eqref{eq:height_H} directly via binomial tail ratios.
\end{proof}

\subsection{The finite clock injection lemma}\label{sec:clock}

An independent draw from each row can use a label twice. Instead, give each possible row--label pair a Poisson clock. When it rings, match the row and label if both are still free. The resulting partial matching never repeats a label. The difficulty is to match every row and avoid all the bad events while keeping the probabilities of small patterns close to their independent upper bounds.

\begin{theorem}[Injection by Poisson clocks]\label{thm:clock}
Let $s \ge 2^{100}$ be an integer, let $g \ge 1$ with $\ln g \le s^{100}$ be the number of host labels, and let finitely many rows have output laws $\widehat{p}_a$ (each output specifying one label) whose label marginals $p_a(y)$ satisfy
\[
  \max_{a,y} p_a(y) \;\le\; s^{-20000},
  \qquad
  \max_y \sum_a p_a(y) \;\le\; 10^{-8}.
\]
Suppose finitely many bad predicates each read at most $s^5$ rows, each row is read by at most $s^5$ predicates, and each predicate has product-law probability at most $s^{-4000}$. Then there exists a probability law on outputs with \emph{distinct} labels that avoids every bad predicate and satisfies, for every set $J$ of at most $s^5$ rows,
\begin{equation}\label{eq:clock_dom}
  \Prb(O_a = o_a \;\forall a \in J)
  \;\le\; (1 + s^{-50})\prod_{a \in J}\widehat{p}_a(o_a).
\end{equation}
\end{theorem}

The two hypotheses on $p_a(y)$ play different roles. The first prevents any row from concentrating on one label. The second limits total competition for a label. Inequality~\eqref{eq:clock_dom} controls the probability of prescribing several outputs at once, even though the outputs are now dependent.

\begin{proof}[Proof sketch]
First discard outputs in each row whose conditional probability of an incident bad predicate exceeds $s^{-2000}$ (losing $\le s^{-1995}$ mass per row, costing $\le 1 + s^{-1900}$ on $s^5$ rows). Pad with dummy rows so every label column sums to $\vartheta = \ceil{10^{-6}g}/g$, and run independent Poisson processes of rate $p_a(y)$ on each edge through horizon $T = 1000\ln s$, matching whenever both endpoints are free.

To decide whether a row is unmatched or a predicate fails, trace the relevant clock rings backward in time from the rows in question. Stop and declare the exploration too large if the number of active vertices reaches $L = s^{100}$. Partition each bad event according to the \emph{exact set} $A$ of active endpoints and join pieces whose active sets intersect. Conditional on arrival times across the cut $(A, A^c)$, the interior and exterior data are independent. Both the piece $E_A$ and any union of pieces disjoint from $A$ are nondecreasing in the cut arrival times. Positive covariance gives the non-neighbor bound for the conditional LLL. This use of the exact active set lets us work in continuous time.

Three estimates suffice to choose the LLL weights. They hold even after inserting up to $J_0 = \ceil{10^6\ln s}$ fixed arrivals.
\begin{enumerate}
  \item \emph{Exploration size.} A supermartingale potential with $E(t) = e^{2\sqrt{\vartheta} t}$ bounds $\Prb(\text{giant}) \le e^{-s^{89}}$.
  \item \emph{Free endpoints.} Compensated jump martingales track free-row and free-label rates within $s^{-2999}$ of the solution of $z' = -qz$, $q' = -\vartheta zq$ outside probability $e^{-s^{9997}}$.
  \item \emph{Prescribed matches.} Deleting the $k \le s^5$ target endpoints and integrating cut-edge absences against $\int_0^T z(t)q(t)\,dt \le 1$ bounds ordinary target match probabilities by $(1+s^{-1000})\prod_a \widehat{p}_a(o_a)$ and unmatched singletons by $s^{-999}$.
\end{enumerate}
Summing over truncated decreasing-time walks from any vertex $v$ via the Poisson distinguished-arrival identity bounds total incidence at $v$ by $s^{-980}$. Assigning each bad active-set piece charge twice its raw probability gives neighbor charge sum $\le 2L s^{-980}$, yielding simultaneous avoidance and total comparison factor $\exp(4s^5 L s^{-980})(1+s^{-1000})(1+s^{-1900}) \le 1 + s^{-50}$.
\end{proof}
\section{When a witness gives an embedding}\label{sec:early}

Suppose a test in Section~\ref{sec:reduction} finds a family that survives every allowed deletion. We explain how the different kinds of witnesses lead to a monochromatic cube. Each argument uses the same host with $N=B\cdot 2^n$ labels per side and $n\ge T_{9010}$. It can use any exclusions obtained in earlier tests.

The cases differ in what makes a common neighbor likely. A color may be nearly certain on a broad set, slightly more likely than its rival on a narrower set, or unusually common for pairs of labels within a cluster. In each case we must spread the choices across the host while preserving that advantage.

\subsection{Broad-side and small-grid embeddings (Stage 1)}\label{sec:broad_grid}

A side is broad when no individual label carries much weight. A \emph{tag} is a random index selecting a law or a pair of laws. The bounds on the mean below refer to the average over this index, separately for each label.

With $d_* = 2^{-100000}$, $D_0 = d_*/4$, $d = 160 d_*/10^9$, $c = d/80$, $p_0 = c/2$, $p_7 = d/(8\cdot 10^9)$, and $A = 2^{2000000}$, set $\alpha_{\mathrm{bg}} = A^{-100}$, $m_{\mathrm{bg}} = \ceil{n^{\alpha_{\mathrm{bg}}}}$, and $T_{\mathrm{bg}} = \ceil{m_{\mathrm{bg}}^{0.001}}$.

\begin{lemma}[Broad sides and small grids]\label{lem:broad_grid}
Under $B \ge e^{A^{100}}$ and $n \ge 2^{2^{2^{2^{A^{1000}}}}}$ (satisfied by $B = T_{6010}$, $n \ge T_{9010}$), each of the following yields a monochromatic injective copy of $Q_n$ (in either orientation):
\begin{enumerate}
  \item \textbf{Constant broad side.} A finite random tag $I$ gives laws $\mu_I$ of width $\le n^{1/4}$ with pointwise mean $\le K_0/N$, such that for each tag at least $\chi N$ second-side labels have $G$-degree $\ge 0.95$ against $\mu_I$ ($A \ge K_0, 1/\chi$).
  \item \textbf{Polynomial broad side.} A finite random tag gives pairs $(\mu_i, \nu_i)$ with both means $\le K/N$, $w(\mu_i) \le n^{1/4}$, $N\|\nu_i\|_\infty \le n^{d_*}$, and every $y \in \supp\nu_i$ has $G$-degree $\ge 1 - n^{-p_0}$ against $\mu_i$ ($A \ge 10^5 K$).
  \item \textbf{Small grid.} Every pair $(\sigma, \tau)$ with $N\|\sigma\|_\infty \le n^{D_0}$ and $w(\tau) \le n^{1/4}$ has both color densities $> n^{-c}$, and a family of pairs of widths $\le n^{d/2}$ with second-support $G$-degree $\ge 1 - e^{-n^p}$ ($p \ge p_7$) is available at tolerance $\lambda_0 \ge 4/A$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof sketch]
For (1) and (2), partition the coordinates into $300$ coarse chunks of length $\floor{n^{0.2}}$, $m_{\mathrm{bg}}$ fine chunks of odd length $\ge n^{0.3}$, and at least $0.999n$ residual bits. Classify states as low ($j \le J$) or high ($j > J$) by the number $j$ of fine chunks whose weights are within $5.5$ of the midpoint. The cutoff $J$ is $\floor{m_{\mathrm{bg}}^{0.05}}$ in (1) and $\floor{m_{\mathrm{bg}}^{0.04}}$ in (2). A single flip can change a chunk's majority only near this midpoint. The local height lemma (Lemma~\ref{lem:height}, $D_s = 10$, $r = \floor{10^{-4}n}$) assigns centers with overlap~\eqref{eq:height_H} verified via generating-function mode bounds ($l \ge 90R \implies$ log-ratio $\le -176R + 110 \le -12R$). The choice of a center depends on the samples, so we must account for the information revealed by that choice. We change measure in three steps.
\begin{enumerate}
  \item Test a high candidate independently of the pool, considering at most $U(J+1)$ possible low keys, where $U=2^{400}$.
  \item For a descriptor $d'$ and observation $o$, factor the probability of a valid presentation as
  \[
    \Prb_y(\text{valid pres. of } d', o \in do) = F_y(o)a_y(o)Q_{d'}(do).
  \]
  This lets us regenerate unobserved arrays independently under the proposed label $y$.
  \item To recover the law for an even vertex, mix over all local descriptors defined by position, including infeasible ones, and trim the posterior using $\tau - u\tau' < -0.02$.
\end{enumerate}
Every odd label marginal satisfies $p_a(y) \le e^{0.01n}/N \le n^{-20000}$ and column sums $\le 10^{-8}$, enabling the clock injection (Theorem~\ref{thm:clock}) and Hall completion.

For (3), use a two-stage LLL with charges $n^{-D_0/4}$ against degrees $n^{3d}, n^{17d}$ and even-row auxiliary separation ($d_H(v_1,v_2) \ge 6 > 4$) to decouple odd neighbors and anchor consultations.
\end{proof}

\subsection{Bias and unequal widths (Stages 1, 2, and 7)}\label{sec:plateau_asym}

Increasing the width allows more concentrated laws, so the largest attainable density cannot decrease. Since the density is at most one, some increment must improve it very little. We use this \emph{plateau} to remove low-degree columns without losing the bias that made the pair useful.

\begin{proposition}[A plateau in the maximum density]\label{prop:plateau}
Take $(\beta,\gamma)$ equal to $(d/4, d/4)$ or $(b(e), 1-z(e))$ ($e \in \{e_1, e_2\}$), $\omega = \min(\beta, 1-\gamma)/1000$, $h = \omega/10^6$, and $L = n^h$. If absolute bias $\ge A = n^{-h}$ is available at widths $(n^\beta, n^\gamma)$ and every pair within twice these widths has density $> e^{-L}$ in both colors, then $K_{N,N}$ contains a monochromatic $Q_n$.
\end{proposition}

\begin{proof}[Proof sketch]
Maximizing color density along incremental width budgets $n^v + j n^{v-\omega/2}$ ($0 \le j \le \floor{n^{\omega/2}/2}$) locates a plateau step where the next increment rises by $< n^{-\omega/3}$. Removing low-degree columns yields a balanced mixture of pairs $(\mu_i, \nu_i)$ with controlled upper tails. Let $S$ be the power of two in $[n^{2\omega},2n^{2\omega})$ and $s=S-1$. A binary search on $\floor{n^{\gamma-\omega}}$ disjoint blocks of $s$ chunks defines a key $g(v)$ changing in at most $1 + 2\log_2 S$ ways per bit flip, with $\Prb(g(v) = g) \le \exp(-n^{\gamma+\omega}/20)$. Draw tuples $W_{c,g}$ of length $k = \ceil{n^{\omega/3}}$ at the centers supplied by Lemma~\ref{lem:height}. For an odd vertex $u$, let $Z_u=\{g(v):v\sim u\}$ be the keys of its neighbors. For a list $D'$ of centers we retain the labels adjacent in color $G$ to all entries of the tuples indexed by $D'\times Z_u$.

The test below checks both the total remaining mass $R$ and the fraction retained when the tuple indexed by $(c,g)$ is included. Write $R_{-c,g}$ for the mass with that tuple omitted. We require a stronger bound for the key of the vertex $u$ itself.
\begin{equation}\label{eq:plateau_41}
  R \ge e^{-Lk|D'||Z_u|},
  \qquad
  \frac{R}{R_{-c,g}} \ge \begin{cases}
    e^{(-\ln 2 + 0.4A)k} & g = g(u),\\
    e^{-Lk} & g \ne g(u),
  \end{cases}
\end{equation}
A zero denominator fails the test. After selection, the support of the posterior on $W_{c,g(v)}$ contains at least $N\exp(-(\ln 2 - 0.2A)n)$ common neighbors. Use prices and Kakutani's theorem to balance the masks of allowed labels. Scattered moments then control column loads, the clock lemma at $s=n$ places the odd vertices, and Hall's theorem places the even vertices.
\end{proof}

\begin{proposition}[Nearly monochromatic pairs of unequal widths]\label{prop:asymmetric}
Assume $\cD^{\pm}(n^\eta, n^\eta; \eta)$ and let $\tau = \eta/8$, $\gamma = 1 - z(e)/2$, $\beta = 2b(e) < \tau/4$, and $\eps = e^{-n^{h_0(e)/2}}$. If a balanced mixture $\Lambda$ of pairs $(\mu_i, \nu_i)$ has widths $\le (n^\gamma, n^\beta)$ and every $y \in \supp\nu_i$ has $G$-degree $\ge 1 - \eps$ into $\mu_i$, then there is a $G$-copy of $Q_n$.
\end{proposition}

\begin{proof}[Proof sketch]
Partition $m' = \ceil{n^\tau}\floor{n^{0.2}}$ special bits into $s = \ceil{n^\tau}$ chunks to form a grid key $g$, drawing an independent hidden $h$-tuple $\Theta_g$ ($h = 10^{10}$) at each key from $R' = \sum_i \Lambda(i)\nu_i^{\otimes h}$. The key records a bin for the weight of each chunk. Let $a$ denote the remaining word and $E(g)$ the keys obtained by moving one bin in one coordinate. The first tests bound how much the hidden tuple can favor a particular index. They impose the posterior bound $\lambda_g(i) \le \exp(hn^\beta + n^{\tau/2})\Lambda(i)$ and require the normalizing mass $Z_g$ of the retained neighbor hits to satisfy $0.8 A_g \le Z_g \le 1.2 A_g$ ($A_g = 2^{-h|E(g)|}$).

The important estimate is an average over the initial sampling. Here $\eps_0=e^{-10^{-4}hs\ln n}$ bounds the probability of an exceptionally small denominator, and $L_n=\exp(100(s+T)\ln n)$ bounds the number of lists, with $T=\ceil{n^{\tau/8}}$. Regenerating unobserved center tags under the proposed tuple $\xi'$ gives a selected posterior with average coordinate marginal $p^0_{g,a}$ satisfying
\begin{equation}\label{eq:asym_81}
  \E_{\mathrm{raw}}[p^0_{g,a}(y)] \;\le\; 3(1 + \eps_0 L_n)\sum_i \Lambda(i)\nu_i(y) \;\le\; \frac{24K}{N},
\end{equation}
so the bound on a single label does not grow with the number of lists considered. Apply the scattered-moment estimate twice, at grid distance $8$ and residual distance $2r+8H+4$. Use the LLL to avoid anchor conflicts, then apply clock injection and average out the posterior before using Hall's theorem.
\end{proof}

\subsection{One-step discrepancy transport (Stages 3, 6, 7)}\label{sec:transport}

Each induction trades a smaller range of widths for a smaller error in the density estimate. We call this step \emph{discrepancy transport}. If the stronger estimate fails persistently on the smaller range, we obtain an embedding instead. The estimate below limits how strongly two independently chosen labels can interact. It is formalized as \texttt{CubeTwo.two\_label}.

\begin{lemma}[Two labels in a Hilbert space]\label{lem:two_label}
Let $x, z$ be independent with finite laws $\mu, \nu$, let $F_x, G_z$ lie in a real Hilbert space with norms $\le M_0$, and let $H$ be linear with $\|H\|_{\mathrm{op}} \le H_0$. Fix $0 < p < 1$, integer $t \ge 1$, and $\lambda = (p/4)^{t+1}/2$. If the conditional mean of $F_x$ (resp.\ $G_z$) on every set of mass $\ge \lambda$ has norm at most $b_0$ and $tb_0^2 \le M_0^2$, then
\begin{equation}\label{eq:two_label}
  \Prb\bigl(|\langle F_x, H G_z\rangle| > 2 H_0 M_0 b_0 / \sqrt{t}\bigr) \;\le\; p.
\end{equation}
\end{lemma}

\begin{proposition}[One step of discrepancy transport]\label{prop:transport}
Let $x_s < x_d$, $0 < h_- < h_+ < 1$ satisfy $x_d < (1-h_+)/10$, $0 < \sigma < x_s/10$, $\chi < \min(x_s, h_-, 1-h_+)/100$, and $h_+ - h_- < \chi/10$. Given $\cD(n^{x_d}, S_d; h_-)$, available bias $\ge n^{-h_+}$ at $(n^{x_s}, S_s)$ yields a monochromatic $Q_n$ under either of the following hypotheses.
\begin{enumerate}
  \item \emph{Power widths.} $S_s = n^{y_s}$, $S_d = n^{y_d}$, $y_s < 1-\sigma < y_d$, $\chi < \sigma/10$.
  \item \emph{Linear widths.} $S_s = \alpha_s n$, $S_d = \alpha_d n$, $100\alpha_s < \alpha_d < 0.01$, $\sigma < \chi/10$, with $\cD(n^{x_d}, \ln K; 1 - e/2)$ and $h_+ \le 1 - e$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof sketch]
Set $a = n^{-h_+}/2$, $b = n^{-h_-}$, $W = n^{x_s/2}$, and $m' = \floor{n^{y_m}}$ with $y_m=(y_s+1-\sigma)/2$ (power) or $\floor{\alpha_d n/10}$ (linear). An odd vertex and its incident edges form a \emph{star}. Fix one active center $c(v)$ per even vertex via the sliced height lemma, partitioning each odd star's names into a core ($\le n^\chi$ names) and outer names (each appearing in $\le r+3$ neighboring odd stars). Applying~\eqref{eq:two_label} to core-prefix degree changes shows that outside core mass $e^{-W/2}$, the clipped final-hit fraction $\widehat{q}_l$ satisfies $|\E[\widehat{q}_l \mid \text{core}] - d_G(X, \nu)| \le 0.01a$ simultaneously across all $n$ neighbors of $v$. To see the cumulative gain, multiply the hit fractions $q_l$ over the neighbors of $v$. Hoeffding's inequality on the product space gives, except with probability at most $e^{-W/3}$,
\[
  \sum_{l\sim v}\ln q_l \ge -n\ln 2 + 0.5na.
\]
Thus the product exceeds the baseline $2^{-n}$ by a factor of at least $e^{0.5na}$. We avoid the bad events on stars, place distinct labels by the clock lemma, and average out the posterior to complete the copy.
\end{proof}

\subsection{Clusters and the first linear width (Stages 4, 5, and 8)}\label{sec:early_cluster}

\begin{proposition}[Clusters in the full cube]\label{prop:full_cluster}
Assume $\cD^{\pm}(n^\eta, n^\eta; \eta)$ and let $(\zeta, \delta) \in \{(1/100, \delta_J), (\gamma_c/2, \gamma_c/10^5)\}$. If a witness violating $\cC(\zeta, \delta)$ is available at tolerance $\kappa$, then $K_{N,N}$ contains a monochromatic $Q_n$.
\end{proposition}

\begin{proof}[Proof sketch]
Reserve $m_s = \floor{n^{200\delta}}$ special bits. Group the odd vertices by projecting the remaining $d = n - m_s$ bits to syndromes on chunks of dyadic size. Each residual multiplicity is at least $2$, except possibly for the single chunk of size one. Put $T=\ceil{n^{141\delta}}$. For a list $\cL$ of $\le L = T + m_s$ center tuples of length $k = \ceil{n^{300\delta}}$, let $F$ be the labels hitting all entries in $\cL$ and $A(J) = \E_{D'}[D'(J)^2]$. The square in $A(F)$ has a probabilistic meaning. After choosing a component $D'$, two independent draws from that component must both land in $F$. This is where the common-neighbor condition for \emph{pairs} enters. Write $F_{-c}$ for the set obtained by omitting tuple $c$. The two tests
\begin{equation}\label{eq:C1}
  A(F) \ge e^{-2k|\cL|},
  \qquad
  \frac{A(F)}{A(F_{-c})} \ge \begin{cases}
    e^{(-\ln 4 + 0.4a)k} & c\text{ internal},\\
    e^{-2k} & c\text{ external},
  \end{cases}
\end{equation}
fail with probability $\le e^{-a^2 k/1000}$ ($a = n^{-\delta}$). When both tests pass, tilting $D'$ by $D'(F)^2$ and enforcing $D'(F)/D'(F_{-c}) \ge e^{(-\ln 2 + 0.08a)k}$ (internal) produces a posterior even row $p^X_{u_0}$ with $N\max p^X_{u_0} \le e^{(\ln 2 - 0.01a)n}$. We balance the tag distributions by a fixed point, bound column loads by scattered moments, and use the clock lemma and Hall's theorem. We reuse the cluster test~\eqref{eq:C1} at dimension $v = h$ in Section~\ref{sec:slice}.
\end{proof}

\begin{proposition}[First linear width]\label{prop:jump}
Under $\cC(1/100, \delta_J)$ (both orientations) and Version~J discrepancy $\cD^{\pm}(n^{1-\delta_J/16}, n^{b(e_1)/2}; 0.95)$, available bias $\ge n^{-1/200}$ at widths $(n^{0.01}, 0.01n)$ yields a monochromatic $Q_n$.
\end{proposition}

\begin{proof}[Proof sketch]
We first exploit the bias on a small subcube, then use a moment estimate to control the remaining coordinates. Keep columns of degree $\ge 1/2 + 2g$ with $g=n^{-0.01}$ and run the experiment on a slice of $h=\floor{n^{0.1}}$ bits. Except with probability $e^{-0.1gk}$, where $k=\ceil{n^{0.2}}$, the resulting row $\sigma_v$ for an even vertex has support size at least $N\exp(-(\ln 2 - 0.5g)h)$.

Choose the tag distributions $p_i$ at a Kakutani fixed point. We require $|m_\pi(x)|\le 4b$ and $\sum_{j:D_{\pi_j}(x)>0.8}p_j\le 10^{-8}$. By greedy clique removal and $\cC(1/100,\delta_J)$ we exclude cliques of size $2\ceil{e^{n^{0.01}}}$ on which every distinct pair has $K_\pi>8n^{-\delta_J}$ (halving by the sign of $m_\pi$ leaves at least $\ceil{e^{n^{0.01}}}$ labels, still absorbed by $\Delta = e^{n^{0.03}}$). These are the inputs to version~J of Theorem~\ref{thm:moment}. For the resulting weights $M_v(x)$ it gives
\[
 \Prb\biggl(\sum_x M_v(x)<1/2\biggr)\le n^{-5P_f},\qquad P_f=10^6.
\]
We apply the local lemma at three points, when choosing tags, when choosing tuples, and during clock injection. Scattered moments control the final column loads.
\end{proof}
\section{Counting common neighbors and assigning patches}\label{sec:moment_alloc}

We now consider the case in which all eight stages of Section~\ref{sec:reduction} succeed in removing their witnesses. Each side still has more than $0.99N$ labels. We have the two discrepancy bounds $\cD^{\pm}(n^{x(e)},\alpha(e)n;1-e)$ for $e\in\{e_1,e_2\}$ and the cluster exclusion $\cC(\gamma_c/2,\gamma_c/10^5)$.

We divide the host into disjoint pairs of sets, one set on each side. Each such \emph{patch} will receive a subcube. Before choosing patches, we give the estimate that makes a patch useful. It bounds the probability that a vertex has too little mass left on common neighbors after the opposite parity class has been sampled.

\subsection{A moment estimate for common neighbors}\label{sec:moment}

We use the estimate twice. Version~J justifies the first jump to linear width in Proposition~\ref{prop:jump} and uses only the earlier discrepancy bound. Version~D uses the stronger bound available after the deletion tests. Both versions use the constants
\begin{equation}\label{eq:moment_consts}
\begin{gathered}
  A_c = 200, \quad P_f = 10^6, \quad R = P_f^2, \quad L = 500R, \quad u = 100L^2, \\
  \xi = \alpha\,2^{-10u-1000}, \quad \theta = \frac{\xi^2}{100\cdot 4^{u+3}}, \quad
  a = \frac{\theta}{100}, \quad C_* = \ceil{2^{10u}/\xi^2}.
\end{gathered}
\end{equation}
All of these constants and their reciprocals lie strictly below $T_{10}$. In Sections~\ref{sec:high}--\ref{sec:low}, $P_f = 10^6$ is the fixed probability-exponent base (also denoted by $P$ in the low-gain case).

\topic{Normalizing the common-neighbor count}
For one color $G$, write $I_x(y) = \ind_G(x,y)$, $f_x = 2I_x - 1$, $m_\pi(x) = \int f_x\,d\pi$, $D_\pi(x) = (1 + m_\pi(x))/2$, and $K_\pi(x,z) = \int f_x f_z\,d\pi$.

Here $D_\pi(x)$ is the probability of hitting a neighbor of $x$, and $K_\pi(x,z)$ measures how often $x$ and $z$ agree in color, counting agreement as $+1$ and disagreement as $-1$.

Let $\tau$ be a first-side law and $\pi_1,\dots,\pi_d$ ($0 \le d \le n$) be second-side laws with widths at most $(V', W')$ inside a host satisfying discrepancy $|d_G - 1/2| \le b$ up to widths $(V, W)$. The table gives the two sets of width limits and the cutoff $r$ for large interactions.
\begin{center}
\small
\begin{tabular}{@{}lcccccc@{}}
\toprule
\textbf{Version} & $V$ & $W$ & $V'$ & $W'$ & $b$ & $r$ \\
\midrule
\textbf{J} (pre-linear jump) & $n^{1-\delta_J/16}$ & $n^{b(e_1)/2}$ & $n^{0.1}$ & $\ln K$ & $n^{-0.95}$ & $n^{-\delta_J/4}$ \\
\textbf{D} (post-linear) & $\alpha n$ & $n^{x_*}$ & $n^{x_*/4}$ & $n^{x_*/4}$ & $n^{-0.96}$ & $\xi$ \\
\bottomrule
\end{tabular}
\end{center}
Assume $|D_{\pi_l}(x) - 1/2| \le 10b$ on $\supp\tau$. Draw independent $Y_l\sim\pi_l$. For each candidate $x$, divide the indicator of a hit by its probability. A missed edge then contributes zero, while each normalized factor has mean one. Write
\[
 a_{l,x} = \frac{f_x - m_{\pi_l}(x)}{1 + m_{\pi_l}(x)},\qquad
 1+a_{l,x}=\frac{I_x}{D_{\pi_l}(x)},\qquad
 Z = \int \prod_{l=1}^d (1 + a_{l,x}(Y_l))\,d\tau(x).
\]
Thus $Z$ has mean one and counts only common neighbors, weighted by $\tau$ and the normalization factors. We need a lower-tail estimate for $Z$.

\topic{Expanding the centered moment}
Take $u$ independent candidates $x_1,\dots,x_u\sim\tau$. The same draw $Y_l$ tests all of them. For a set $J$ of at least two candidates, the interaction $M_{l,J}$ measures the joint contribution of their centered factors. Set
\[
 M_{l,J} = \int \prod_{i\in J} a_{l,x_i}\,d\pi_l,\qquad
 w = \max_{l,J}|M_{l,J}|,\qquad
 P_I = \prod_l\Bigl(1 + \sum_{\substack{J\subseteq I\\ |J|\ge 2}} M_{l,J}\Bigr) \ge 0.
\]
Single factors vanish on integration because they have mean zero. Expanding the power of $Z-1$ gives
\begin{equation}\label{eq:moment_122}
  \E[(Z - 1)^u] = \int \Phi\,d\tau^u,
  \qquad
  \Phi = \sum_{I \subseteq [u]} (-1)^{u-|I|} P_I.
\end{equation}

\begin{theorem}[Centered moment bound]\label{thm:moment}
The first estimate treats moderate interactions. The second shows how to control exceptional interactions when all the sampling laws coincide. Both estimates hold in versions J and D.
\begin{enumerate}
  \item \textbf{Moderate range.} $\int_{\{w \le 2r\}} |\Phi|\,d\tau^u \le n^{-5R}$ and $\int_{\{w \le 2r\}} P_I\,d\tau^u \le 2$.
  \item \textbf{Large-interaction removal (homogeneous $\pi_l \equiv \pi$).} Suppose $\supp\tau$ contains no clique of size $\ceil{e^Q}$ with all distinct pairs $K_\pi > 3\theta$ (Version~D, $Q \ge 1$) or $K_\pi > 8n^{-\delta_J}$ (Version~J, $Q = n^{0.01}$), and set $\Delta = e^{C_* Q}$ (D) or $e^{n^{0.03}}$ (J). Then for every fixed $x$, at most $\Delta$ labels $z \in \supp\tau$ satisfy $|K_\pi(x,z)| > r$, and if $\Gamma := \Delta\max_{x\in\supp\tau} \tau(x) D_\pi(x)^{-d} < 1$, then
  \begin{equation}\label{eq:moment_125}
    \int_{\{w > r\}} \sum_{I \subseteq [u]} P_I\,d\tau^u \;\le\; 2\cdot 4^u \Gamma.
  \end{equation}
  In particular, $\Gamma \le n^{-4R}$ implies $\Prb(Z < 3/4) \le 4^u(n^{-5R} + 2\cdot 4^u \Gamma) \le n^{-2R-10}$.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
The alternating signs in~\eqref{eq:moment_122} cancel every term involving only a proper subset $S\subsetneq [u]$ of the candidates. For the remaining terms, truncate at $L$ interactions. Tail estimates with one or two labels left free (the latter via Lemma~\ref{lem:two_label} with $p = e^{-n^{0.4}}$, $t = \ceil{n^{0.25}}$) plus the mean bound $\E|M_{l,J}| \le n^{-0.4|J|}$ control the moderate range $\{w \le 2r\}$. For $\{w > r\}$, the binomial clique Ramsey bound limits extensions creating an interaction $> r$ to at most $\Delta$ labels per retained subtuple. Retaining a maximal $r$-bounded index set and integrating omitted coordinates yields~\eqref{eq:moment_125}. The module \texttt{MomentMatrix} formalizes the expansion and the combination of the tail estimates.
\end{proof}

\subsection{Assigning subcubes to patches}\label{sec:alloc}

Keep a reserve for the odd vertices whose placement we may postpone. Set aside $\floor{N/3}$ labels on each surviving side (leaving $> 0.65N$ per side). Fix
\begin{gather*}
  M_1 = (10^6 C_*)^2, \quad C_b = 10^7, \quad K_B = A_0 = 10^9 R, \quad M_{\mathrm{lo}} = 10^8, \quad M_{\mathrm{hi}} = 10^{12}, \\
  c_q = 10^{-10}, \quad \omega = a_C/10^{18}, \quad \rho = (a/10^{20})^2, \quad \beta = \frac{1}{1000(1 + K_B + 2A_0)},
\end{gather*}
and let $Q_{\mathrm{bd}}$ be the least power of two $> M_1 Q_0$, with $K_{\mathrm{bd}} = 2^{100 C_* Q_{\mathrm{bd}}} < T_{1013} < D = T_{3010}$.

\topic{Choosing a patch}
Measure the remaining bias and clustering by two scales $g$ and $q$. Both are maxima over powers of two $t\ge 2$, with value $1$ if the set is empty. For $g$, seek bias at least $t/n$ between sets of size at least $N e^{-t^{a_B}}$. For $q$, in either orientation seek sets of total size at least $N e^{-t^{a_C}}$ on each side, with the second set divided into bins of size at least $e^t$. Distinct labels in a bin must have sign inner product greater than $\theta$ under the uniform law on the first set.

Recompute these scales after each extraction. Proposition~\ref{prop:residual_scales} gives $g \le n^{\iota/2}$ and $q < n^{\gamma_c}$ throughout. Until the extracted sizes sum to at least $N/10$, select a patch $(X_i,Y_i)$ with $|X_i|=|Y_i|=M_i$ by the following rule. The parameter $h_i$ counts internal coordinates and $s_i$ measures the gain available in the patch.
\begin{itemize}
  \item \textbf{Bounded scales.} If $\max(g,q)<M_1Q_0$, take a single patch of size $M_i=N/2$ with $h_i=s_i=0$ and stop.
  \item \textbf{Direct bias.} If $g>M_1q$, take $M_i\ge N e^{-g^{a_B}}/100$ with $D_{\pi_i}(x)\ge 1/2+g/(4n)$ for $\pi_i=\unif(Y_i)$. Set $h_i=0$ and $s_i=g/1000$. The gain is high if $g>K_B\ln n$ and low otherwise.
  \item \textbf{Clusters.} In the remaining case $g\le M_1q$ and $q\ge Q_0$. Take $M_i\ge N e^{-q^{a_C}}/100$ and bins of size $d_i=\floor{e^{q/2}}$, with red codegrees at least $1/4+3a$ within each bin. Cap the bin size at $\floor{e^{\sqrt{\ln n}}}$ in the high-gain small-bin case.

  For $q\le(\ln n)^{c_q}$ the gain is low and we take $M=M_{\mathrm{lo}}$. Otherwise the gain is high and we take $M=M_{\mathrm{hi}}$. In this latter case the bins are small for $q\le(\ln n)^2$ and large for $q>(\ln n)^2$. Let $h_i$ be the least power of two at least $q^M$ and put
  \[
    k_i=\ceil{h_i^{3\omega}},\qquad T_i=\ceil{h_i^\omega},\qquad s_i=a h_i/10^6.
  \]
\end{itemize}

\topic{Assigning prefixes}
In the bounded case use only its patch, with $S=M_i=N/2$ and $\ell_i=0$. Otherwise group patches by case, orientation, and color. Keep the class of largest total size $S\in[N/1000,N]$. A prefix of length $\ell_i$ fixes the first $\ell_i$ bits, leaving a fraction $2^{-\ell_i}$ of the cube. Round each desired share $M_i/S$ up to a power of two, so $M_i/S\le 2^{-\ell_i}<2M_i/S$.

Rounding can make the shares sum to more than one. Take them in decreasing order and stop when the sum first reaches one. It cannot overshoot, since every earlier share and one itself are multiples of the last share. Keep just these patches. The consecutive intervals of these lengths in $[0,1)$ determine disjoint binary prefixes covering the cube.

Flipping a prefix bit leads to another patch, a different one for each such bit. The trailing sets of $h_i$ internal coordinates are nested. Outside the bounded case, the prefix length and the loss in host size are small compared with the gain,
\begin{equation}\label{eq:alloc_130}
  \ell_i,\; \ln(N/M_i) \;\le\; \frac{s_i}{1000u},
  \qquad \ell_i,\, \ln(N/M_i),\, h_i < n^\iota.
\end{equation}

\topic{Removing exceptional labels}
The comparison law $\pi_i$ describes how we expect to sample from $Y_i$. In the direct and bounded cases it is $\unif(Y_i)$. In the cluster cases it may be any law with $M_i\max\pi_i\le e^{10 k_i T_i}$. Uniform subsampling approximates its degree and pair tests to error $n^{-3}$. To see which exclusions apply, let $G_i$ and $Q_i$ be the following powers of two above the remaining bias and cluster scales. An interval denotes the unique power of two it contains.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Case & Bias scale $G_i$ & Cluster scale $Q_i$\\
\midrule
Bounded & $Q_{\mathrm{bd}}$ & $Q_{\mathrm{bd}}$\\
Direct bias & $2g$ & $[g/\sqrt{M_1},2g/\sqrt{M_1})$\\
Clusters & $[q^{C_b},2q^{C_b})$ & $q^2$\\
\bottomrule
\end{tabular}
\end{center}
Too many labels with exceptional degrees would give a witness at $G_i$. Too many disjoint cliques of strongly correlated labels would give bins witnessing $Q_i$ with the sides reversed. The exclusions let us remove the exceptional labels at a total cost of fewer than $aM_i$ labels from $X_i$.

The same retained set works for every profile within $\ell_1$-distance $n^{-3}$. This stability will let us vary the sampling laws in the fixed point argument below. Write $D_i(x)=D_{\pi_i}(x)$ for the degree into the same patch. On the retained set we have
\begin{equation}\label{eq:alloc_131}
  |D_i - \tfrac{1}{2}| \le \frac{K_{\mathrm{bd}}}{n}\text{ (bounded)},\quad
  \tfrac{1}{2}+\frac{g}{4n} \le D_i \le \tfrac{1}{2}+\frac{4g}{n}\text{ (direct)},\quad
  |D_i - \tfrac{1}{2}| \le \frac{s_i}{100un}\text{ (cluster)},
\end{equation}
The degree error into other patches is at most $3b$, with $b=n^{-0.96}$. The conflict bound is $\Delta_i = e^{C_* Q_i}$ ($\le K_{\mathrm{bd}}$ in bounded mode, $\le e^{s_i}$ otherwise). Within-bin codegrees remain $\ge 1/4 + a$.

\subsection{Choosing the sampling laws on internal slices}\label{sec:slice}

In a cluster patch, fix the coordinates outside the last $h_i$ positions. The remaining subcube is an \emph{internal slice}. Sampling on this slice produces a law on labels, but the labels we retain depend on the comparison laws in the other patches. We need the laws we get back to agree with the ones we started with.

We choose all the laws together. To keep any one label from receiving too much mass, we also choose prices as in Section~\ref{sec:conv_N}. The domain is the product polytope of $(\pi_i, z_i)$ (laws with $M_i\max\pi_i \le e^{10k_iT_i}$ and price vectors $z_i \in \Delta(Y_i)$).

To read the next statement, let $W$ record the random choices made before sampling labels within a slice. Given $W$, each group $g$ of odd vertices draws a bin $D'$ with law $q_g^W$. Its vertices then draw labels independently from the uniform law $U_g^W(D')$ on the permitted part of that bin. Their individual law is $p_g^W=\sum_{D'}q_g^W(D')U_g^W(D')$. For an even vertex $v_0$, $V_{v_0}$ records that its neighboring groups and local center lists pass their validity tests. A zero row $\sigma_{v_0}$ means the internal choices have failed to leave a usable distribution.

\begin{proposition}[Fixed point for internal slices]\label{prop:slice_fp}
There is a cluster profile $(\pi_i)$ with $\max_y\pi_i(y)\le 11/M_i$ and a translation-invariant experiment $W$ on the internal slices of each patch. They satisfy the following conditions.
\begin{enumerate}
  \item Every permissible cluster scale satisfies $d_i \ge 2^{100000}$, $h_i \le d_i^{0.001}$, $8e^{2k_i T_i} \le d_i^{0.001}$, and $\eps_i := \exp(-0.001 a k_i h_i) \le d_i^{-10000}$.
  \item Conditional on $W$, each valid group $g$ has bin law $q_g^W(D') \le 4 e^{2k_i T_i} d_i / M_i$, within-bin uniform support size $|\supp U_g^W(D')| \ge \frac{1}{2} d_i e^{-1.5 k_i T_i}$, and internal even row $\sigma_{v_0}$ satisfying $N\max\sigma_{v_0} \le 2^{h_i} e^{-500 s_i}$ and raw mean $\E_{W,\mathrm{int}}[\sigma_{v_0}(x)] \le 1000/(a M_i) \le D/(4 M_i)$.
  \item The slice event $\cH = \bigcap_{v_0}\{V_{v_0},\, \Prb_{\mathrm{int}}(\sigma_{v_0} = 0 \mid W) \le \eps_i\}$ satisfies $\Prb_W(\cH^c) \le e^{-h_i^{1+\omega/100}} \le 10^{-8}$.
  \item In high modes, $\pi_i = \E_W[p_g^W]$. In low mode, conditioning $W$ on $\cH$ and pretrimming bins to $\Prb_{\mathrm{int}}(\sigma_{v_0}=0 \mid W, D'_g = D') \le \sqrt{\eps_i}$ for all $\le h_i^2$ incident stars gives exact mean $\pi_i = \E_{W\mid\cH}[\sum_{D'} q_g^{\mathrm{in},W}(D') U_g^W(D')]$ with $\|\pi_i^0 - \pi_i\|_{\mathrm{TV}} \le d_i^{-4000}$ and finite categorical support $\ln|\supp W| \le n^2$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof sketch]
The set of discarded labels can change abruptly as the laws vary. To get a continuous map, we randomize among nearby choices. Triangulate the product polytope via $8N\ceil{\ln(100 N n^3)}$ barycentric subdivisions so every simplex has $\ell_1$-diameter $\le 1/(N n^3)$, storing the cleaned laws of Section~\ref{sec:alloc} and the sets of bins allowed by the prices (at least $4/5$ of the bins) at every vertex. Sampling mesh vertices via continuous barycentric weights and running the single-chunk syndrome projection and cluster test~\eqref{eq:C1} at $v = h_i$ produces a continuous map $(\pi, z) \mapsto \pi^{\mathrm{out}}(\pi, z)$ into the same polytope. At a fixed point the prices place all their weight on labels of maximum probability. Applying Kakutani's fixed point theorem to $(\pi, z) \mapsto \{\pi^{\mathrm{out}}(\pi, z)\} \times \prod_i \arg\max_{z'_i \in \Delta(Y_i)} z'_i\cdot\pi_i$ yields $\max_y \pi_i(y) = z_i\cdot\pi_i \le 11/M_i$ with every used mesh corner within $\ell_1$-distance $n^{-3}$ of the fixed point.
\end{proof}
\section{Completing the embedding}\label{sec:high_low}

We return to the bipartite statement needed in the face reduction.

\begin{theorem}[The large-dimension bound]\label{thm:bipartite_tail}
For every integer $n \ge m = T_{9010}$, every two-coloring of $K_{N,N}$ with $N = B\cdot 2^n = T_{6010}\cdot 2^n$ contains a monochromatic injective copy of $Q_n$.
\end{theorem}

If any witness survives the deletion rule, Section~\ref{sec:early} gives the required copy. Otherwise we have the patches of Section~\ref{sec:alloc}. The table below indicates which matching argument to use. The bounded case belongs to the low-gain group because it gives no guaranteed increase in common-neighbor mass.

\begin{center}
\small
\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\textwidth}{@{}l Y Y@{}}
\toprule
\textbf{Gain} & \textbf{Cases} & \textbf{How to finish} \\
\midrule
High & Direct bias, clusters with small bins, clusters with large bins & Bound the total mass at each label and apply Hall's theorem. \\
Low & Bounded scales, direct bias, clusters & Delay some odd vertices and count obstructions to matching pairs. \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{High gain and the column bound}\label{sec:high}

Recall from~\eqref{eq:moment_consts} that $P_f = 10^6$ and $R = P_f^2$, and write $b = n^{-0.96}$, $l = \ln n$. For an even vertex $v$ in patch $i$, write $L_v$ for the odd neighbors in its own patch and $H_v$ for those reached by flipping a prefix bit. We call these the bulk and crossing neighbors, respectively. In a cluster patch the internal slice has already accounted for internal neighbors, so products over the remaining bulk neighbors omit the internal flips. The number of vertices of each parity in the patch is $m_i = 2^{n-\ell_i-1}$, with $m_i / M_i \le 1000/B$.

\topic{High direct bias}
For each candidate label $x$, start with a uniform weight and apply one normalized hit test for each odd neighbor, as in Section~\ref{sec:moment}. Let $\sigma_v$ be uniform on the cleaned support of patch $i$ and let $j(b')$ denote the patch of $b'$. Set
\[
 Z_v(x) = \sigma_v(x)\prod_{b'\sim v} \frac{I_x(Y_{b'})}{D_{j(b')}(x)}.
\]
Expose the $\ell_i\le n^\iota$ crossings first. The remaining mass lies in $[0.99,1.01]$ except with probability $2\ell_i e^{-n^{x_*}/2}$. Write $\tau$ for the normalized law after these crossings. Since $s_i = g/1000 > K_B l/1000$, the bulk gain $D_i(x)^{-|L_v|} \le 2^{|L_v|} e^{-0.4g}$ gives $\Delta_i \max_x (\tau(x) D_i(x)^{-|L_v|}) \le e^{-200 s_i}$, so Version~D of Theorem~\ref{thm:moment} yields $\Prb(\sum_x Z_v(x) < 1/2) \le n^{-R}$. Apply Theorem~\ref{thm:clock} with $s=n$ to place distinct odd labels while avoiding every such failure. We can now normalize each even row at a cost of at most two. Scattered moments bound the resulting column sums strictly below one, so Hall's theorem completes the cube.

\topic{Clusters with high gain}
In both high cluster modes, $s_i \ge l^{90}$, $\eps_i \le e^{-1000 s_i}$, and $\ln d_i \ge \frac{1}{2} l^{c_q/4}$ (with $\ln d_i \ge l^2/3$ in large bins). For clusters we must also account for the choices already made on the internal slice. Given this history $W$, keep only the labels in a set $J_v$ on which the new hit probabilities are well controlled. The weight becomes
\[
  Z_v(x) = \sigma_v(x)\ind_{J_v}(x)\prod_{b'\in L_v \cup H_v} \frac{I_x(Y_{b'})}{D_{b'}^W(x)},
\]
where $D_{b'}^W(x) = \int I_x\,dp_{g(b')}^W$ and $J_v \subset X_i$ enforces $|D_{b'}^W(x) - 1/2| \le 2b$ on all external neighbors plus $1/2 \le \prod_{b'\in L_v} (D_{b'}^W(x)/D_i(x)) \le 2$. Write $J_v^0$ for the set obtained by imposing these conditions only on bulk neighbors. The first test controls each external neighbor separately. The product test prevents small errors across the bulk neighbors from accumulating. Use the LLL with weights $e^{-s_i}$ to condition the slice histories on three events. We require the interaction bound $T_v(W)\le e^{-100s_i}$ from~\eqref{eq:moment_125}, the bound $|X_i\setminus J_v^0|/M_i\le e^{-n^{0.2}}$ on the excluded fraction, and the slice event $\cH$ of Proposition~\ref{prop:slice_fp}(3). Together they give
\[
 \Prb_{\mathrm{ref}}\biggl(\sum_x Z_v(x)<1/2\;\Big|\; W\biggr)\le n^{-R}.
\]

Let $\cA$ be the event that the odd column sums at this point are at most $10^{-14}$. On $\cA$, assign bins using the conditional LLL. Give a mass failure on a star weight $n^{-5P_f}$. For excessive loads grouped by dyadic size, give each certificate weight $2^{k_j}$ times its original probability. The total incident weight for these certificates is at most $n^{-10P_f}$. This keeps the realized column sums at most $10^{-8}$. The size of the bins now determines how we assign distinct labels.
\begin{itemize}
  \item \emph{Large bins.} Individual atoms satisfy $d_i^{-0.95} \le n^{-20000}$, so Theorem~\ref{thm:clock} ($s = n$) injects odd labels directly while avoiding mass failures.
  \item \emph{Small bins.} Apply Lemma~\ref{lem:small_bin} independently inside each physical bin (exact singleton marginals, joint factor $e^{k d_i^{-0.04}}$) and condition on avoiding star mass failures with charges $n^{-5 P_f}$.
\end{itemize}
In both cases, expand the $n$th moment of the load at a fixed label $x$, summing over the even vertices $E_i$ in the patch. Mark intersections of cores within radius $100\rho h_i$, nonisolated vertices in the crossing graph, and repeated small bins. This gives
\[
 \E\biggl[\ind_{\cA}\biggl(m_i^{-1}\sum_{v\in E_i}M_i Z_v(x)\biggr)^n\biggr]
 \le [10^5(D+1)]^n.
\]
With positive probability all even column sums are below $1/2$ before normalization. Each row has mass at least $1/2$, so normalization leaves the column sums below one. Hall's theorem applies as before.

\subsection{Low gain and deferred choices}\label{sec:low}

In the bounded, low direct, and low cluster cases we have $h_i\le l^{0.1}$, $\ell_i\le l$, and $M_i\ge N/n$. The gain $s_i$ may be zero. The preceding estimate then gives too little control over the largest column sum among exponentially many labels.

We postpone a logarithmic number of classes of odd vertices. Each even vertex has many neighbors in these classes, so it has fewer constraints to meet at the start. As we place the postponed vertices, we update the distribution of possible labels for each even vertex. At the end we sample two distinct candidates per vertex and look for one representative from each pair.

\topic{Choosing the late vertices}
The \emph{syndrome} of a cube vertex is the sum, over its nonzero coordinates, of the coordinate labels in a binary vector space. Flipping one bit adds its coordinate label. Take a binary vector space $H$ of size $H_* \in [n, 2n)$, a hyperplane $H_0$, and a subspace $L_0 \not\subset H_0$ of size $r \in [A_0 l, 2A_0 l)$ ($A_0 = 10^9 R$), labeling coordinates by distinct elements of $H$ that include all of $H_0$. Arrange that internal coordinates lie in distinct cosets modulo $L_0$. Odd vertices with syndrome in $L_0$ form $r$ \emph{late} classes. Alternate the classes inside and outside $H_0$. Since the labels include the entire hyperplane, every even vertex $v$ has $p(v) \in [r/2, r]$ late neighbors (at most one internal). From the $\floor{N/3}$ labels reserved on the second side, set aside $r$ disjoint late reserves of size $M_{\mathrm{late}} = \floor{N/(10r)}$.

\topic{Allocating labels in small bins}
Group vertices according to their outer words, the bits outside the internal slice. When $h_i=0$, use singleton bins ($d_i=1$). Greedily color the outer words so words at distance at most $l^3$ receive different colors. Batch each color into cells of at most $n^{200}$ cube words, keeping whole slices together. Assign each cell $L_i = \ceil{10^{16}n^{200}/d_i}$ slots via a uniform injection into patch $i$'s bins. In cluster mode, typical pools (probability $\ge 1 - e^{-n^{0.8}}$) admit exact-marginal bin calibration (joint cost $e^{d_i^{-0.05}k}$) followed by exact-marginal within-bin label calibration (joint cost $e^{d_i^{-0.01}k}$) via the following standalone lemma.

\begin{lemma}[Exact marginal probabilities in small bins]\label{lem:small_bin}
For $d \ge 2^{100000}$ labels, probability rows with atoms $\le d^{-0.95}$ and column sums $\le 0.4$ admit a random injection with those exact singleton marginals and joint upper comparison $e^{k d^{-0.04}}$ to their independent product on any $k \le d^{0.025}$ distinct rows.
\end{lemma}

\begin{proof}[Proof sketch]
Following~\cite{OAI26}, calibrate the row weights by a fixed point on the simplex so that the collision-conditioned injection (controlled by Theorem~\ref{thm:clock} at scale $s = \floor{d^{0.05}}$, since column sums are $\le 0.4$ and atoms $\le d^{-0.95}$) hits the prescribed singleton marginals exactly while retaining joint upper comparison $e^{k d^{-0.04}}$ on any $k \le d^{0.025}$ rows. In cluster mode, the bin-pool size $L_i = \ceil{10^{16} n^{200}/d_i} \gg d_i$ gives the stronger bin-level factor $e^{d_i^{-0.05}k}$.
\end{proof}

In other words, any individual row keeps its original distribution. For several rows we have an upper bound on their joint probabilities, which is enough for the subsequent tests.

\topic{Repairing the initial placement}
Before placing the late neighbors, let $B_v^e$ denote its early neighbors outside the internal slice. Internal hits are already included in $\sigma_v$. Define
\[
 U_v(x) = \sigma_v(x)\prod_{b'\in B_v^e} \frac{I_x(y_{b'})}{D_{\pi_{i(b')}}(x)},\qquad M_v = \sum_x U_v(x).
\]
Three things can go wrong. The total mass $M_v$ may fall below $1/2$. Omitting at most $l^4$ external tests may leave a list of more than $e^{l^8}$ labels. Finally, two draws from the normalized row may put too much mass on exceptional pairs. These are the pairs in $\cB_i$ for which $|K_{\pi_i}(x,z)|\le\xi$ but $|K_{\pi_j}(x,z)|>n^{-1.03}$ for some patch $j$. The last test fails if $(U_v/M_v)^{\otimes 2}(\cB_i)>e^{-n^{0.2}}$ when $M_v\ge 1/2$.

Let $S_v$ be the union of these events. For valid initial data with up to $20R$ external choices fixed, $\Prb(S_v)\le n^{-2R}$. Running $T = \ceil{l^2}$ priority-ordered Moser--Tardos resampling rounds over the cell-scope graph (degree $\le n^{203}$) drives every residual $S_v$ probability below $n^{-900000T}$.

\topic{Placing the late classes}
Split each patch $X_i$ into $\chi_i$ palettes, where $\chi_i = 1$ when $h_i = 0$ (bounded and low direct modes) and $\chi_i \le e^{s_i}$ in low cluster mode. In the latter case, a binary linear map on $\{0,1\}^{h_i}$ whose kernel contains no nonzero word of weight at most $500\rho h_i$ exists with image size $\chi_i \le e^{s_i}$ by the Hamming ball volume bound, since $\rho = (a/10^{20})^2$ and $s_i = a h_i / 10^6$ give $H_2(500\rho)\ln 2 \ll a/10^6$. Each palette is a separate set of labels for a group of even vertices, retaining initial palette mass $a_v \ge 1/(4\chi_i)$ on valid histories ($a_v = 1$ when $\chi_i = 1$). Process the $r$ late classes in the order $j=r,\dots,1$. With $j$ classes left, $\tau_w^j$ is the law obtained by restricting $U_w$ to its palette and the hits already required by late neighbors, then normalizing. Put $\delta=x_*/100$. At each late role $b'$, draw a price-balanced mask of size $\ceil{M_{\mathrm{late}}/2}$ and independent $m = \ceil{n^{0.25}}$-sample sketches from each neighboring $\tau_w^j$, conditioning the mask on empirical hit fractions $\ge 1/2 - e_{w,j}$ ($e_{w,j} = B^{-\beta}e^{-\beta s_i}2^{-\beta j}$). We check three things at each late vertex. The samples must have few conflicts, each prefix must satisfy the discrepancy bound (including pair moments $\int I_x I_z\,dU = 1/4 \pm 10b$ for all nonconflicting pairs $|K_{\pi_i}(x,z)| \le \xi$) as earlier choices are revealed, and the empirical hit fractions must approximate the true ones (yielding true hit mass $m_{w,j} \ge 1/2 - 3e_{w,j}$).

For the prefix test, erase the target outer word and stop the martingale $R_t$ that tracks the change in survival probabilities. Its second moment $V_t\le 2$ gives failure probability at most $e^{-n^{10\delta}}$.

At the end of the initial sampling, trim bin images with high incidence ($w_i(z)>n^{-30000T}$) and use a swap coupling in the LLL at cost $1+n^{-10000T}$ to control all three tests. At each late stage, the clock lemma at scale $s = \floor{\exp(n^{\delta/2})}$ injects the late labels while maintaining future alarm bounds $a_q = \exp(-n^\delta + q n^\delta/(2r))$.

\topic{Conditioning the final pair draw on nonconflict}
At the end of all $r$ late stages, on the global completion event $\cF$ (which has $\Prb(\cF) \ge 3/4$), conditional on the completed run, every even vertex $v$ independently draws an ordered pair $(x_v, z_v)$ from $\tau_v^0 \otimes \tau_v^0$ conditioned on \emph{nonconflict}, $|K_{\pi_i}(x_v, z_v)| \le \xi$, and forms the unordered pair $e_v = \{x_v, z_v\}$:
\[
  \Prb\bigl((x_v, z_v) = (x, z) \mid \text{completed run}\bigr)
  \;=\; \frac{\tau_v^0(x)\,\tau_v^0(z)\,\ind_{\{|K_{\pi_i}(x,z)| \le \xi\}}}{Z_v},
\]
where $Z_v := \sum_{x,z} \tau_v^0(x)\tau_v^0(z)\ind_{\{|K_{\pi_i}(x,z)| \le \xi\}}$. Since $K_{\pi_i}(x,x) = 1 > \xi$, every nonconflicting pair has distinct endpoints $x_v \ne z_v$ (and excludes twin labels with identical colored neighborhoods, which also have $K_{\pi_i}(x,z) = 1 > \xi$).

We verify $Z_v \ge 1/2$ at our explicit scales across all three low-gain modes. Let $p_{\mathrm{ext}}(v) \in [p(v)-1,\, p(v)]$ be the number of external late neighbors of $v$. Combining $N = B\cdot 2^n$, the degree bounds~\eqref{eq:alloc_131}, and the crossing bound $|D_{\pi_j} - 1/2| \le 3b$ ($\ell_i \le l$, $b = n^{-0.96}$) gives:
\begin{itemize}
  \item \emph{Bounded mode} ($h_i = s_i = \ell_i = 0$, $\chi_i = 1$, $M_i = N/2$): $\sigma_v(x) \le 4/N$ and $(2D_i(x))^{-1} \le (1 - 2K_{\mathrm{bd}}/n)^{-1} \le e^{4K_{\mathrm{bd}}/n}$ over at most $n$ bulk neighbors yield $U_v(x) \le (4e^{4K_{\mathrm{bd}}}/B)\,2^{-p_{\mathrm{ext}}(v)}$.
  \item \emph{Low direct mode} ($h_i = 0$, $\chi_i = 1$, $\ln(N/M_i) \le s_i/(1000u)$ by~\eqref{eq:alloc_130}): $\sigma_v(x) \le 2/M_i$ and $(2D_i(x))^{-1} \le (1 + g/(2n))^{-1} \le e^{-g/(3n)}$ over $|B_v^{\mathrm{bulk}}| \ge 0.99n$ bulk neighbors yield $U_v(x) \le (4e^{-329s_i}/B)\,2^{-p_{\mathrm{ext}}(v)}$.
  \item \emph{Low cluster mode} ($\chi_i \le e^{s_i}$): Proposition~\ref{prop:slice_fp}(2) gives $N\max\sigma_v \le 2^{h_i}e^{-500s_i}$, the factor $2^{h_i}$ cancels $2^{n-h_i-p_{\mathrm{ext}}(v)}$, and $(2D_i(x))^{-1} \le (1 - s_i/(50un))^{-1}$ over at most $n$ bulk neighbors yields $U_v(x) \le (2e^{-499s_i}/B)\,2^{-p_{\mathrm{ext}}(v)}$.
\end{itemize}
On $\cF$, dividing by $M_v \ge 1/2$, palette mass $a_v \ge 1/(4\chi_i)$, and the $p(v)$ late hit fractions $m_{v,j} \ge 1/2 - 3e_{v,j}$ (noting $2^{p(v)-p_{\mathrm{ext}}(v)} \le 2$ and $\sum_{j=1}^r e_{v,j} \le B^{-\beta}/(1 - 2^{-\beta}) \ll 1/24$ since $\beta^{-1} = 1000(1+K_B+2A_0) < T_{10}$ while $B = T_{6010}$) cancels $2^{-p_{\mathrm{ext}}(v)}$ and gives
\[
  \|\tau_v^0\|_\infty \;\le\;
  \begin{cases}
    128 e^{4K_{\mathrm{bd}}} / B & \text{(bounded)},\\
    128 e^{-328 s_i} / B & \text{(low direct and low cluster)}.
  \end{cases}
\]
By the conflict degree bound of Section~\ref{sec:alloc}, every $x \in \supp(\tau_v^0)$ has at most $\Delta_i = e^{C_* Q_i}$ conflicting partners $z$ (including $z = x$) with $|K_{\pi_i}(x,z)| > \xi$, where $\Delta_i \le K_{\mathrm{bd}} < T_{1013}$ in bounded mode and $\Delta_i \le e^{s_i}$ otherwise. Hence
\[
  1 - Z_v \;\le\; \Delta_i \|\tau_v^0\|_\infty
  \;\le\;
  \begin{cases}
    128 K_{\mathrm{bd}} e^{4K_{\mathrm{bd}}}/B < T_{1015}/T_{6010} < 1/2 & \text{(bounded)},\\
    128 e^{-327 s_i}/B < 1/2 & \text{(low direct/cluster)}.
  \end{cases}
\]
Thus $Z_v \ge 1/2$, so for every unordered pair $\{x,z\}$,
\begin{equation}\label{eq:nonconflict_pair_law}
  \Prb\bigl(e_v = \{x,z\} \mid \text{completed run}\bigr)
  \;\le\; 4\,\tau_v^0(x)\,\tau_v^0(z)\,\ind_{\{|K_{\pi_i}(x,z)| \le \xi\}}.
\end{equation}

We need a bound on the probability of seeing many specified pairs together. The pairs are dependent because vertices can share earlier choices. The next theorem records that dependence through a graph on the even vertices. In this statement $m$ counts nonisolated vertices, independently of the dimension threshold in~\eqref{eq:master_scales}.

\begin{theorem}[Joint probabilities of candidate pairs]\label{thm:late_to_eq14}
Fix one patch $i$ and one palette with actual label count $\widehat{M} \in [M/2, 2M]$ ($M = M_i/\chi_i$) and role count $R' = 2^{n-\ell_i-1}/\chi_i$. Join two roles in the interaction graph $E$ if their direct cells intersect or they share a late neighbor (maximum degree $D_g \le n^{204}$). Under the nonconflict-conditioned pair draw~\eqref{eq:nonconflict_pair_law}, for every set $S$ of $p \in [1, \floor{n/20}+1]$ distinct roles with rank $j = p - \#\mathrm{comp}(S)$ and $m \le 2j$ nonisolates, there exist symmetric nonnegative kernels $H_{v,S}$ vanishing whenever $|K_{\pi_i}(x,z)| > \xi$ (in particular on the diagonal $x=z$) with
\[
  \max_x \sum_z H_{v,S}(x,z) \;\le\; \frac{2^{20} D}{\widehat{M}},
  \qquad
  \max_{x,z} H_{v,S}(x,z) \;\le\; \frac{e^{0.01n}}{\widehat{M}^2},
\]
such that for all pair prescriptions $(x_v, z_v)_{v\in S}$,
\begin{equation}\label{eq:pair_mass_14}
  \Prb\bigl(\cF,\; e_v = \{x_v, z_v\}\;\forall v \in S\bigr)
  \;\le\; 2^{r+3}\,4^p\, e^{0.01nm + 4(\ln 4)pj} \prod_{v\in S} H_{v,S}(x_v, z_v).
\end{equation}
\end{theorem}

The first bound on $H_{v,S}$ controls pairs with one specified endpoint. The second, smaller bound applies when both endpoints are fixed. The exponential factor in~\eqref{eq:pair_mass_14} accounts for shared choices. For a set of isolated vertices, $m=j=0$ and this factor is one.

\begin{proof}[Proof sketch]
By~\eqref{eq:nonconflict_pair_law}, both sides vanish if any prescribed pair has $|K_{\pi_i}(x_v,z_v)| > \xi$; assume $|K_{\pi_i}(x_v,z_v)| \le \xi$ for all $v \in S$.

Two distinct cube vertices share at most two neighbors. Consider a component of size $t_a$. If several vertices use the same late neighbor, keep one incidence and charge the rest to pairs of vertices sharing that neighbor. Summing over components, the number removed is at most
\[
 2\sum_a \binom{t_a}{2} \le p \sum_a (t_a - 1) = p j.
\]
The same bound applies to shared early bulk neighbors. The two counts together cost at most $4^{2pj}\le 4^{4pj}$.

Integrate over the late stages in reverse order. At each retained incidence $v \sim b_s$, the side-data prefix moment test controls the conditional hit integral for the nonconflicting pair $(x_v,z_v)$, bounding $4 I_{x_v}(y_{b_s})I_{z_v}(y_{b_s})$ by $\exp(O((1+h_i) e_{v,s}))$ after integration. After the terminal and swap comparisons, isolated vertices factor: for fixed $x$ and nonconflicting $z$, each external bulk pair-hit ratio satisfies $\E_{\pi_i}[I_x I_z]/(D_i(x)D_i(z)) = 1 + (K_{\pi_i}(x,z) - m_i(x)m_i(z))/(4 D_i(x)D_i(z)) \le 1 + 2\xi$ (as $|m_i| \ll \xi$ in all three low-gain modes), yielding the entrywise bound $e^{2\xi n + o(n)}/\widehat{M}^2 \le e^{0.01n}/\widehat{M}^2$ (as $\xi \ll 10^{-3}$), while summing over nonconflicting $z$ combines $|K_{\pi_i}(x,z)| \le n^{-1.03}$ with the exceptional-pair tail bound to give a base isolated kernel $G_v$ with row sums at most $8D/M$. For nonisolated vertices, each retained early bulk query on a nonconflicting pair has expectation $\frac{1}{4}(1 + m_{\pi_i}(x) + m_{\pi_i}(z) + K_{\pi_i}(x,z)) \le 4^{-1} e^{0.005}$, so summing over repeated masks in the calibrated bins and slices gives the joint early bound $4^{-k}e^{0.005k}$ (absorbed into $e^{0.01nm}$ alongside the base nonisolated kernel $G_v(x,z) = \widehat{M}^{-2}\ind_{\{|K_{\pi_i}(x,z)|\le\xi\}}$). Absorbing the per-vertex normalization constants ($2/Z_v \le 4$, $M_v^{-2} \le 4$, palette factor $16$, late-slack $\le 4$, and internal-late $\le 4$, product $\le 4096$) into $H_{v,S} = 4096 G_v$ (using $4096 \cdot 16 D/\widehat{M} = 2^{16} D/\widehat{M} \le 2^{20} D/\widehat{M}$ and $4096 \le e^{0.009n}$) yields~\eqref{eq:pair_mass_14} and both kernel bounds.
\end{proof}

\newpage
\subsection{Counting obstructions to a matching}\label{sec:walk}

Return to the square in Figure~\ref{fig:square}. If two vertices both have the pair $\{a,b\}$, we can place one at $a$ and the other at $b$. If three vertices have that same pair, Hall's condition fails. More generally, draw a multigraph whose vertices are labels and whose edges are candidate pairs, one edge for each even vertex. Choosing distinct representatives means assigning each edge to one of its endpoints without using an endpoint twice. A set of edges with too few endpoints is exactly an obstruction to Hall's condition.

\begin{theorem}[Hall's condition via ordered walks]\label{thm:ordered_walk}
Under Theorem~\ref{thm:late_to_eq14} and $\Prb(\cF) \ge 1/2$, the probability that $\cF$ occurs and some patch and palette fail to admit distinct representatives from $\{e_v\}$ is strictly less than $1/2$. Consequently, there exists a single outcome in $\cF$ yielding an injective monochromatic copy of $Q_n$.
\end{theorem}

\begin{proof}
Fix one patch and palette. If Hall's condition fails, take an inclusion-minimal deficient set of edges. It has more edges than vertices. A vertex of degree one would allow us to remove its edge and still have a deficiency. Thus every degree is at least two, and the degree sum forces some degree to be at least three. Start two edge-disjoint walks at that vertex, stopping each when it first revisits a vertex already seen. Reverse the second walk and prepend it to the first. The combined walk uses $p\ge 3$ distinct edges but visits only $p-1$ distinct labels. Thus two of the $p+1$ positions repeat earlier labels.

Stop the count at $T=\floor{n/20}$. It suffices to count two kinds of walks. A long walk gives a prefix of $T$ edges with no further restriction. A short walk has $3\le p<T$ edges and two repeat positions.

Set $K = 2^{20} D$, $\lambda = e^{0.01n}$, $A = 2^{r+3}$, $d = K/\widehat{M}$, $a = \lambda/\widehat{M}^2$, and $L_p = \lambda 4^{4p}$. For an ordered list $f$ of distinct roles on the walk, let $m_f$ count the nonisolated roles and let $b(f)$ count positions whose role interacts with an earlier one. Every nonisolated role is counted in at least one direction, forward or backward. Thus we can average the costs of the two orders,
\[
 L_p^{m_f} \le \frac{1}{2}(L_p^{2b(f)} + L_p^{2b(f^{\mathrm{rev}})}).
\]
Applying~\eqref{eq:pair_mass_14} and summing over the ordered lists bounds the probability of failure together with $\cF$ in one instance by
\begin{equation}\label{eq:walk_181}
  A \widehat{M} \beta^T + \sum_{3 \le p < T} A (8R')^p \widehat{M} p^4 d^{p-2} a^2,
  \qquad \beta = 8 R' d.
\end{equation}
The first term counts the long prefixes. In the sum over short walks, $p^4$ allows for the two repeat positions and the earlier occurrences they match. At an ordinary step we sum over the next label, using the row bound $d$. At a repeat both endpoints are specified, so we use the smaller bound $a$. This explains the factor $d^{p-2}a^2$.

Since $n \ge T_{9010} \ge 10^{12}$, $U := 2^T$ satisfies $R', \widehat{M} \ge 2^{0.98n} \ge U^{19}$, $\widehat{M} \le U^{21}$, $B R' \le 2000 \widehat{M}$, and $B = T_{6010} \ge 2^{63} D$, giving $\beta \le 8\cdot 2000 K/B \le 2^{-28}$. Each term in~\eqref{eq:walk_181} is at most $U^{-6}$. Summing over at most $n^2\le U$ instances gives total failure probability on $\cF$ at most $2U^{-5}<1/2\le\Prb(\cF)$. Some outcome in $\cF$ therefore succeeds in every instance. The palettes and patches are disjoint, so their representatives give distinct labels for all even vertices. The odd vertices already occupy distinct labels on the opposite side. This proves Theorem~\ref{thm:bipartite_tail}. The face reduction in Theorem~\ref{thm:face_transfer} now gives Theorem~\ref{thm:main}.
\end{proof}
\clearpage
\appendix
\section{Random injections with nonuniform row distributions}\label{app:lll}

Suppose $r$ rows choose labels in $[m]$ independently, with respective laws $\mu_1,\dots,\mu_r$. The rows may favor different labels. We want to enforce distinct choices and avoid local bad events without making any prescribed pattern on a few rows much more likely. This appendix develops the sampling result stated in Theorem~\ref{thm:lll_summary}.

Write $\Pindep$ for the product law and $\Inj([r],[m])$ for the set of injections. The \emph{scope} of an event or a function is the set of rows it reads. Each bad event in $\cE$ reads at most $d$ rows, each row occurs in at most $\Delta$ events, and each event has probability at most $p$ under $\Pindep$. For $S\subseteq\cE$, write $B_S=\bigcap_{E\in S}E^c$. We seek a law $Q$ on injections that avoids every event in $\cE$. Our benchmark for a local comparison is
\[
  \E_Q[W] \;\le\; (1 + \eps)\,\E_{\Pindep}[W]
  \qquad\text{for all } W \ge 0 \text{ of row-scope } \le k.
\]
Taking $W$ to be an indicator gives a probability bound. The comparison is one-sided because patterns that repeat a label must disappear altogether. We use the matrix entries $W_{a,y} := \mu_a(y)$, maximum entry $\delta := \max_{a,y} \mu_a(y)$, and \emph{column load} $\Lambda := \max_{y \in [m]} \sum_{a=1}^r \mu_a(y)$.

\subsection{Why conditioning on distinct labels is delicate}\label{app:lll_obstructions}

For uniform rows, the swapping argument of Lu--Sz\'ekely~\cite{LS07} gives $P(D\mid B_S)\le P(D)$ when the patterns in $S$ share neither rows nor labels with $D$. For general rows, conditioning the product law on distinct choices gives the weighted law $P(\sigma)\propto\prod_{a=1}^r W_{a,\sigma(a)}$. Three examples explain why the uniform argument does not carry over directly. We index rows and labels from zero in the first two examples.
\begin{enumerate}
  \item \emph{The swap inequality can fail~\cite{Gur11}.} For disjoint edges $D = \{X_0 = 0\}$ and $E = \{X_1 = 1\}$, $P(D \mid E^c) \le P(D)$ is equivalent to $P(D \cap E) \ge P(D)P(E)$, which already fails at $r = 2, m = 3$ with $\mu = (1/5, 1/5, 3/5)$.
  \item \emph{Conditioning can force a choice even when $\Lambda$ is small.} With $r = L$ rows where row~$0$ is uniform on $\{0,\dots,L-1\}$ and each row $b \ge 1$ is uniform on $\{b\} \cup O_b$ ($|O_b| = L-1$, disjoint private sets), $\Lambda = 2/L \to 0$, yet conditioning on the row-and-label-disjoint event $B_S = \bigcap_{b=1}^{L-1}\{X_b \notin O_b\}$ forces $X_0 = 0$, giving $P(D \mid B_S)/\Pindep(D) = L \to \infty$.
  \item \emph{Removing popular labels can empty a row.} Deleting labels $y$ with exposure $e(y) > \tau$ can erase $100\%$ of the support of a small-support row even when average deleted mass is $O(1/r)$.
\end{enumerate}

We use two approaches. When rows compete heavily for labels, we exploit shared groups of nearly uniform labels (Theorems~\ref{thm:B1} and~\ref{thm:B2}). When the column load is small, the weighted law itself works under explicit conditions (Theorem~\ref{thm:A}). Proposition~\ref{prop:lower_wall} explains the limitation of a comparison with the independent law for arbitrary rows.

\subsection{Shared groups of labels at constant column load}\label{app:lll_thmB}

The idea is to separate two choices. Each row chooses a group of labels according to its own distribution. Within a group we use a single random permutation, so two rows cannot receive the same label. We call the groups \emph{shells}.

Suppose rows are partitioned into blocks $b$ ($r_b \le r$ rows) with disjoint label sets $Y_b = \bigsqcup_j Y_{b,j}$ ($m_{b,j} = |Y_{b,j}|$) on which every row $\mu_a$ ($a \in b$) is either zero or $(1+\gamma)$-flat, meaning that the largest weight on the shell is at most $1+\gamma$ times the smallest. Write $p_{a,j} := \mu_a(Y_{b,j})$, expected shell load $L_{b,j} := \sum_{a \in b} p_{a,j}$, and support count $r_{b,j}^{\mathrm{supp}} := |\{a \in b : p_{a,j} > 0\}|$. Let $\eta_a$ be the mass removed from row $a$ when we discard highly exposed labels and small shells. The surviving shells $Y'_{b,j}$ have sizes $m'_{b,j} \ge M_{\min}$ and renormalized shell weights $p'_{a,j} = \mu_a(Y'_{b,j})/(1-\eta_a)$.

\topic{When each shell has room for all eligible rows}
Assume $m'_{b,j}\ge r_{b,j}^{\mathrm{supp}}$. For each shell fix a different position for every row that can choose it. In each block, independently, construct $\Pshell$ as follows.
\begin{enumerate}
  \item Each row $a$ independently draws a shell $J(a)\sim p'_{a,\cdot}$.
  \item For every $(b,j)$, draw an independent uniform permutation $\pi_{b,j}$ of $Y'_{b,j}$.
  \item Give row $a$ the label at its position in the chosen permutation, $X_a:=\pi_{b(a),J(a)}(a)$.
\end{enumerate}
A pattern $D$ prescribes labels for specific rows. We can force it by changing the shell choices of those rows and swapping the required labels into their positions. This yields a comparison with the shell law itself. It is important to distinguish this reference law from the original independent law.

\begin{theorem}[Permutations within shells $\Pshell$]\label{thm:B1}
Suppose $m'_{b,j} \ge r_{b,j}^{\mathrm{supp}}$ for every shell. Then the following hold.
\begin{enumerate}
  \item Every realization of $\Pshell$ is injective.
  \item \textbf{The Lu--Sz\'ekely inequality.} For any $\Pshell$-realizable pattern $D$ and any row-and-label-disjoint family $S$, overwriting $J'(a) := j_a$ on $a \in \mathrm{rows}(D)$ and applying Lu--Sz\'ekely swaps inside each shell $\pi_{b,j}$ preserves $B_S$ and induces the exact conditional law $\Pshell(\cdot \mid D)$, giving
  \[
    \Pshell(D \mid B_S) \;\le\; \Pshell(D)
  \]
  with constant one for every column load.
  \item \textbf{Local expectations.} Write $D_\sigma$ for the pattern specified by an assignment $\sigma$ on rows $R$, and $\Gamma(D_\sigma)$ for its neighboring bad events. Whenever the lopsided LLL weights $x_j$ satisfy $\prod_{j \in \Gamma(D_\sigma)}(1 - x_j) \ge c$ for every $R$-assignment $\sigma$, the conditioned law $Q_{\mathrm{shell}} := \Pshell(\cdot \mid B_\cE)$ satisfies $\E_{Q_{\mathrm{shell}}}[W] \le c^{-1}\E_{\Pshell}[W]$ for every $W \ge 0$ of scope $R$.
  \item \textbf{Sampling algorithm.} Because $(J, \pi)$ is a product of independent categorical variables and independent uniform permutations, overwrite-and-swap defines a commutative resampling oracle~\cite{AIK19}, so Iliopoulos's algorithm~\cite{Ili18} approximates the LLL-distribution in expected polynomial time.
\end{enumerate}
\end{theorem}

\topic{When a shell can overflow}
A shell may have fewer labels than rows eligible to choose it. What matters in a particular draw is how many rows actually choose the shell. The following construction, $\Pover$, allows temporary overflow and treats it as an additional bad event.

Draw all $J(a)\sim p'_{a,\cdot}$ independently, without conditioning on capacity. Let $A_{b,j}$ be the rows choosing shell $(b,j)$ and put $R_{b,j}=|A_{b,j}|$. If $R_{b,j}\le m'_{b,j}$, choose a uniform injection from $A_{b,j}$ into $Y'_{b,j}$. Otherwise use a uniform bijection onto
\[
 Y'_{b,j}\cup\{\bot_1,\dots,\bot_{R_{b,j}-m'_{b,j}}\}.
\]
These extra symbols record the excess rows. To exclude them in the final assignment, add the overflow events
\[
 O_{b,j,T}:=\{J(a)=j\ \forall a\in T\},\qquad |T|=m'_{b,j}+1
\]
to the local lemma. Avoiding all these events means that no shell exceeds its capacity. In the dependency graph on real-label patterns and overflow events, assign each overflow event $O_{b,j,T}$ row set $T$ and label set $Y'_{b,j}$ (the entire shell $(b,j)$). Two events are adjacent if they share a row or a label; thus a family $S$ is row-and-label-disjoint from $O_{b,j,T}$ precisely when no event in $S$ uses any row in $T$ and no event in $S$ uses any label in $Y'_{b,j}$ (in particular, $S$ contains no other overflow event on shell $(b,j)$).

\begin{theorem}[Temporary overflow under $\Pover$]\label{thm:B2}
With the dependency graph above (in which $O_{b,j,T}$ has row set $T$ and label set $Y'_{b,j}$):
\begin{enumerate}
  \item For any realizable real-label pattern $D$ using $t_{b,j}$ rows in shell $(b,j)$ with $\rho(D) < 1$ and any family $S$ row-and-label-disjoint from $D$ with $\Pover(B_S) > 0$,
  \[
    \Pover(D \mid B_S) \;\le\; \bigl(1 - \rho(D)\bigr)^{-1}\,\Pover(D),
  \]
  where $N'_{b,j} := \sum_{c \in b \setminus \mathrm{rows}(D)} \ind_{\{J(c) = j\}}$ counts the other rows choosing shell $(b,j)$ and $\rho(D) := \sum_{(b,j): t_{b,j}\ge 1} \Prb(N'_{b,j} > m'_{b,j} - t_{b,j})$ is exponentially small by Chernoff.
  \item For any overflow event $O_{b,j,T}$ and any family $S$ sharing no row with $T$ and no label with $Y'_{b,j}$ with $\Pover(B_S) > 0$,
  \[
    \Pover(O_{b,j,T} \mid B_S) \;\le\; \Pover(O_{b,j,T}).
  \]
\end{enumerate}
Consequently, under the LLL and $(1+\gamma)$-flatness hypotheses of Theorem~\ref{thm:lll_summary} (with $\eps \in (0,1)$ and renormalized shell loads $L'_{b,j} = \sum_{a \in b} p'_{a,j}$), the collision-free LLL transfer holds whenever $m'_{b,j} \ge C\max(L'_{b,j}, d^2, k^2/\eps, \ln(k/\eps))$ for an absolute constant $C \ge 12$, independently of the block size $r_b$.
\end{theorem}

\begin{proof}
Sample $(J, X) \sim \Pover$. For part~1, construct $(J', X')$ by setting $J'(a) := j_a$ for each $(a,y_a) \in D$ and $J'(c) := J(c)$ for $c \notin \mathrm{rows}(D)$. In each old shell $(b',j')$ that loses one or more rows of $\mathrm{rows}(D)$, remove those rows sequentially: at each removal of a row $a$ from the current active set $A^{\mathrm{cur}}$ of size $R^{\mathrm{cur}}$, simply drop $a$ if $R^{\mathrm{cur}} \le m'_{b',j'}$ or $a$ currently holds $\bot$; if $R^{\mathrm{cur}} > m'_{b',j'}$ and $a$ holds a real label $w \in Y'_{b',j'}$, promote a uniformly random $\bot$-row in $A^{\mathrm{cur}} \setminus \{a\}$ to $w$. In each shell $(b,j)$ with $t_{b,j} \ge 1$, force each $(a_\ell, y_\ell) \in D$ sequentially: if $a_\ell$ is already in the shell, swap it with the holder of $y_\ell$ (or assign $a_\ell \mapsto y_\ell$ if $y_\ell$ is vacant); if $a_\ell$ is newly added, assign $a_\ell \mapsto y_\ell$ if $y_\ell$ is vacant, and if $u$ holds $y_\ell$, set $a_\ell \mapsto y_\ell$ and move $u$ to $\bot$ if the shell now exceeds capacity or to a uniformly random vacant label otherwise. The resulting law $P^*_D$ of $(J', X')$ satisfies $J' \sim \Pover(\cdot \mid J|_{\mathrm{rows}(D)} = j_D)$ and $X' \mid J' \sim \Pover(\cdot \mid J', D)$ exactly, while preserving every $E \in S$ (no row holding a label outside $\mathrm{labels}(D)$ is disturbed, and $J' = J$ off $\mathrm{rows}(D)$). Hence $P^*_D(B_S) \le \Pover(B_S)$. Writing $f(J') := \Pover(D \mid J') = \prod_{(b,j)} (\max(m'_{b,j}, t_{b,j} + N'_{b,j}))_{(t_{b,j})}^{-1}$, the Radon--Nikodym derivative satisfies
\begin{align*}
  \frac{\Pover(J', X' \mid D)}{P^*_D(J', X')}
  &\;=\; \frac{f(J')}{\E_{P^*_D}[f(J')]}
  \;\le\; \frac{\max f}{\E_{P^*_D}[f]} \\
  &\;\le\; \frac{1}{\Prb(\forall (b,j)\text{ with } t_{b,j} \ge 1,\; N'_{b,j} \le m'_{b,j} - t_{b,j})}
  \;\le\; \frac{1}{1 - \rho(D)},
\end{align*}
giving $\Pover(B_S \mid D) \le (1-\rho(D))^{-1} P^*_D(B_S) \le (1-\rho(D))^{-1}\Pover(B_S)$ and thus part~1 by Bayes' rule.

For part~2, if $\Pover(O_{b,j,T}) = 0$ the bound is trivial; otherwise overwrite $J'(a) := j$ for all $a \in T$ and keep $J'(c) := J(c)$ for $c \notin T$. In every other shell $(b',j') \ne (b,j)$, remove $T \cap A_{b',j'}$ sequentially using the same drop-or-promote rule above (so the resulting injection or overflow bijection on $A_{b',j'} \setminus T$ is exact uniform while every surviving real-label holder keeps its label). In shell $(b,j)$ itself, draw $X'|_{A'_{b,j}}$ freshly and uniformly. Because $O_{b,j,T}$ depends only on $J|_T$, $(J', X')$ has the exact law $\Pover(\cdot \mid O_{b,j,T})$. Because $S$ shares no row with $T$ and no label with $Y'_{b,j}$, every $E \in S$ that holds in $(J, X)$ still holds in $(J', X')$, so $\Pover(B_S \mid O_{b,j,T}) \le \Pover(B_S)$, which is equivalent to part~2. For the LLL consequence, assigning overflow charges $x(O_{b,j,T}) := e^{\beta m'_{b,j}} \Pover(O_{b,j,T})$ yields total shell overflow charge $\sum_{|T|=m'_{b,j}+1} x(O_{b,j,T}) \le (e^{1+\beta} L'_{b,j}/(m'_{b,j}+1))^{m'_{b,j}+1}$ by the elementary symmetric polynomial bound $e_s \le (L'_{b,j})^s/s!$, which is exponentially small for $m'_{b,j} \ge C L'_{b,j}$ ($C \ge 12 > 4e$).
\end{proof}

To read the correction factor in part~1, reserve the $t_{b,j}$ positions required by $D$ in each shell it uses. The sum $\rho(D)$ bounds the chance that some such shell lacks room for the other rows, and $(1-\rho(D))^{-1}$ accounts for that loss of capacity. In part~2, assigning $O_{b,j,T}$ the entire shell $Y'_{b,j}$ as its label set is necessary: with one shell $\{y\}$ of size $1$, two rows choosing it with probability $1/2$ each and a third always choosing it, taking $S = \{\{X_3 = y\}\}$ (row-disjoint from $T = \{1,2\}$ but using $y \in Y'_{b,j}$) gives $\Pover(O_{b,j,\{1,2\}} \mid X_3 \ne y) = 2/5 > 1/4 = \Pover(O_{b,j,\{1,2\}})$. In the LLL application, every overflow event $O_{b,j,T}$ has $|T| = m'_{b,j} + 1$ rows and $|Y'_{b,j}| = m'_{b,j}$ labels, so its neighborhood charge is still controlled by $e^{\beta m'_{b,j}}$ and the stated shell-size threshold follows.

\topic{Interpreting a numerical comparison}
It matters whether we condition on a pattern occurring or on its avoidance. Suppose each of $r=20$ rows chooses the same designated shell of size $m_0=10$ with probability $p_0=1/2$. Take $D=\{X_1=1\}$ and $E=\{X_i=i,\ 2\le i\le 10\}$, so $E$ fixes $s=9$ further labels in that shell. The joint probability ratio is
\[
 \frac{\Pover(D\cap E)}{\Pover(D)\Pover(E)}\approx 1.94097003.
\]
Thus conditioning on $E$ increases the probability of $D$. Conditioning on $E^c$, as in the avoidance inequality, decreases it in this example.

\subsection{Small column loads and the limits of comparison}\label{app:lll_thmA}

For small loads we can work directly with the product law conditioned on injectivity. The bound has two factors. One accounts for labels already in use and the other for the bad events that touch the rows being tested.

\begin{theorem}[Small column loads]\label{thm:A}
Let $\mu_1,\dots,\mu_r$ be arbitrary probability laws on $[m]$ with $W_{a,y} = \mu_a(y)$ and column load $\Lambda = \max_y \sum_{a=1}^r W_{a,y}$, and let $P(\sigma) \propto \prod_{a=1}^r W_{a,\sigma(a)}$ on $\Inj([r],[m])$.
\begin{enumerate}
  \item \textbf{General bound.} If $C \ge 1$ and $x \in (0, 1)$ satisfy $C\Lambda < 1$, $(1 - C\Lambda)^{-1}(1 - x)^{-\Delta} \le C$, and $p(1 - C\Lambda)^{-d}(1 - x)^{-d\Delta} \le x$, then $Q := P(\cdot \mid B_\cE)$ is well-defined and for every $W \ge 0$ of row-scope $\le k$,
  \[
    \E_Q[W] \;\le\; \frac{1}{(1 - C\Lambda)^k (1 - x)^{k\Delta}}\,\E_{\Pindep}[W].
  \]
  \item \textbf{Taking $C=2$ and $x=2p$.} If $d(\Lambda + \Delta p) \le 1/4$ and $k(\Lambda + \Delta p) \le \frac{1}{4}\ln(1+\eps)$ ($\eps > 0$), then $\E_Q[W] \le (1+\eps)\E_{\Pindep}[W]$ without deleting labels or introducing separate events for collisions.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof sketch]
For a set $A$ of rows let $\cE_A$ consist of the events supported on $A$, and write $P^A$ for the weighted injection law on those rows. For $S\subseteq\cE_A$, let $Z(A;B_S)$ be the total weight of injections avoiding $S$. Induct on $(|A|,|S|)$ in lexicographic order, maintaining three assertions at once.
\begin{enumerate}
  \item The remaining weight $Z(A;B_S)$ is positive.
  \item Each row satisfies $P^A(\sigma(a)=y\mid B_S)\le C W_{a,y}$.
  \item For $E\in\cE_A\setminus S$, we have $P^A(E\mid B_S)\le x$.
\end{enumerate}
To add row $a$ to $A'=A\setminus\{a\}$, first impose only the events $S_0$ in $S$ that avoid $a$. By the second assertion, the mass lost to occupied labels is at most
\[
 \sum_z W_{a,z}\sum_{b\in A'}P^{A'}(\sigma(b)=z\mid B_{S_0})\le C\Lambda.
\]
For a test on rows $R$, at most $|R|\Delta$ events touch the test. By the third assertion, imposing each of these events' complements retains at least a fraction $1-x$ of the mass. Combining the two estimates gives the factors in the stated bound.
\end{proof}

\topic{A finite example}
Consider $r=6$ rows and $m=30$ labels, with $\delta=0.20$ and $\Lambda=0.20$. Here $r\delta=1.20>1$, so the largest entry alone gives a poor estimate of competition for a label. There are six bad events with $d=2$, $\Delta=2$, and $p=0.01$. Thus $d(\Lambda+\Delta p)$ exceeds the cutoff in part~2 of Theorem~\ref{thm:A}. The example illustrates the general bound in part~1. Exact enumeration of the $39{,}202$ positive-weight injections over all $2^6=64$ subsets $S\subseteq\cE$ gives
\[
 \max_{S,a,y} P(\sigma(a)=y\mid B_S)/W_{a,y}=1.038907\le 1.6.
\]
The largest ratio $Q(D)/\Pindep(D)$ is $1.056094$ for $k=2$ and $1.076004$ for $k=3$.

\topic{A limitation for arbitrary rows}
The test that simply asks whether all sampled labels are distinct has expectation one under every injection law. Its expectation can be much smaller under independent sampling. The following construction quantifies this difference.

\begin{proposition}[Lower bound and transition at $\Lambda=1/2$]\label{prop:lower_wall}
For any $\Lambda \in (0, 1]$, partitioning $k$ rows into $k/s$ blocks of $s$ rows each uniform on a private set of size $L = \ceil{s/\Lambda}$ and testing $W(\sigma) = \ind\{\sigma\text{ injective on }[k]\}$ gives, for \emph{every} injective law $Q$ (including Sinkhorn, max-entropy, and permanent-tilted measures),
\[
  \max_{W \ge 0,\; |\mathrm{scope}(W)|\le k} \frac{\E_Q[W]}{\E_{\Pindep}[W]}
  \;\ge\; \exp\!\left(\Bigl(\frac{1}{2} - o(1)\Bigr)k\Lambda\right)
  \qquad (s \to \infty).
\]
A second example concerns a tree of depth $t$ and branching factor $L$, with load $\Lambda$ at each internal hub. Give the root a private label of small positive weight. As $L\to\infty$ and this weight tends to zero, the ratio of the root's probability of receiving that label to its original weight tends to $1/(1-p_1)$, where
\[
 p_t=\Lambda,\qquad p_j=\frac{\Lambda}{\Lambda+(1-\Lambda)(1-p_{j+1})}.
\]
With no additional bad events, the factor is bounded by $\frac{1-\Lambda}{1-2\Lambda}$ for $\Lambda<1/2$, grows as $t+1$ at $\Lambda=1/2$, and grows exponentially as $\Theta((\frac{\Lambda}{1-\Lambda})^t)$ for $\Lambda>1/2$.
\end{proposition}

\begin{remark}[Relation to the product-space local lemma]
The asymptotic comparison in Theorem~\ref{thm:A} can also be obtained from the product-space local lemma~\cite{EL75,HSS11}. The coupled induction improves the finite threshold from $4/27$ to $1/4$ without adding collision events. Theorems~\ref{thm:B1} and~\ref{thm:B2} address a different setting in which the column load can stay of constant order and the rows share a partition into shells.
\end{remark}
\section{Constants and numerical estimates}\label{app:constants}

We compare constants by taking logarithms. No numerical evaluation of a tower is needed.

\subsection{Order of the constants}\label{app:tower_table}

Recall $T_0=10^6$, $T_{j+1}=2^{T_j}$, and $F(T_j)=T_{j+1000}$. For $x\ge10^6$, the function $10000\log_2 x$ starts below $x$ and has derivative less than one. Hence $T_j^{10000}<T_{j+1}$. Also $\ln T_{j+2}=(\ln 2)T_{j+1}>T_j$. Table~\ref{tab:constants} lists the principal scales.

\begin{table}[htbp]
\centering
\small
\begin{tabularx}{\textwidth}{@{}l l Y@{}}
\toprule
\textbf{Symbol} & \textbf{Definition} & \textbf{Use in the proof} \\
\midrule
$T_0, T_{j+1}$ & $T_0 = 10^6,\; T_{j+1} = 2^{T_j}$ & Tower of powers of two \\
$d_*$ & $2^{-100000}$ & Starting exponent for Stage~1 density tests \\
$J(e_1), J(e_2)$ & $\ceil{1000/\chi(e)} < 2^{101000}$ & Step counts for the two inductions \\
$A_{\mathrm{bg}}$ & $2^{2000000}$ & Stage~1 constant, $A_{\mathrm{bg}}^{1000} < T_2$ \\
$P_f, R, L, u$ & $10^6,\; 10^{12},\; 5\cdot 10^{14},\; 100L^2$ & Moment constants, all $< T_{10}$ \\
$Q_0$ & $T_{1010}$ & Scale cutoff for (N) with $A = T_{100}$ \\
$Q_{\mathrm{bd}}, K_{\mathrm{bd}}$ & Least $2^j > M_1 Q_0$, $2^{100 C_* Q_{\mathrm{bd}}}$ & Bounded case, $K_{\mathrm{bd}} < T_{1013}$ \\
$D$ & $T_{3010}$ & Dominates $4000/a$, $K_{\mathrm{bd}}$, and low-mode constants \\
$B$ & $T_{6010}$ & Host size $N = B\cdot 2^n$, $B \ge F(D)$ \\
$F(B)$ & $T_{7010}$ & Parameter $A$ in (N) at $n, \ln n, \ln\ln n$ \\
$m$ & $T_{9010}$ & Threshold for the bipartite bound \\
$C$ & $T_{6010}\cdot 2^{T_{9010}} = T_{6010}\cdot T_{9011}$ & Universal multiplier, $T_{9011} < C < T_{9012}$ \\
\bottomrule
\end{tabularx}
\caption{The constants in Theorem~\ref{thm:main}, from the density tests to the face reduction.}\label{tab:constants}
\end{table}

\subsection{Comparing successive scales}\label{app:rational_checks}

\topic{Constants for patches and slices}
Let $J_{\max}=\max(J(e_1),J(e_2))<2^{101000}$ and $c_\alpha=10(1+J_{\max})$. By~\eqref{eq:moment_consts} and Section~\ref{sec:alloc},
\begin{align*}
 \log_2(1/\xi)&\le c_\xi = c_\alpha + 10u + 1000,
 &\log_2(1/\theta)&\le c_\theta = 2c_\xi + 7 + 2(u+3),\\
 \log_2(1/a)&\le c_a = c_\theta+7,
 &\log_2(1/\rho)&\le c_\rho = 2(c_a+67),\\
 \log_2 C_*&\le c_* = 1 + 10u + 2c_\xi,
 &\log_2 M_1&\le c_M = 2(20+c_*).
\end{align*}
Each right-hand side is less than $2^{101100}<T_1$.
Thus every constant fixed before $Q_0 = T_{1010}$ and its reciprocal lie below $T_{10}$, and $B = T_{6010}$ satisfies
\[
  B \ge F(D), \qquad
  (2^{100D})^{100} D^{100} < B^\beta, \qquad
  \frac{10^{11}(D + 1)}{B} < 10^{-14}.
\]

\topic{Gaps between exponents}
In the power induction (Section~\ref{sec:reduction}), successive first-width exponents differ by $b(e)/(2J)$ and second-width exponents by $z(e)/J$, with intermediate dimension gap $t_0 = z(e)/(400J)$. In the linear induction, the first-width gap is $b(e)/(4J)$, $t_0 = \chi(e)/10^4$, and $S_s/S_d = 1/1000$. Every positive gap exceeds $2^{-210000} > 1/T_{10}$, so~\eqref{eq:conv_N} absorbs all rounding and coefficient factors simultaneously across all $20 + 4(J(e_1) + J(e_2)) < L_0$ steps.

\topic{Controlling the tail of the walk count}
Small terms such as $\beta^{48}$ can round to zero in double precision. Instead we bound the sum in~\eqref{eq:walk_181} by a geometric series with first term $81\beta$ and ratio $4\beta$. With the rational bounds $0.69<\ln 2<0.70$, $2.71<e<2.72$, $B=T_{6010}\ge 2^{63}D$, and $\beta\le 2^{-28}$, we obtain
\[
  \sum_{3 \le p < T} p^4 \beta^{p-2}
  \;\le\; \frac{81\beta}{1 - 4\beta}
  \;<\; 1,
  \qquad
  2 U^{-5} \;<\; \frac{1}{2} \;\le\; \Prb(\cF).
\]
\section{Verification and authorship}\label{app:verification}

\subsection{Scope of the formal proofs}\label{app:lean_table}

The formal proofs cover selected implications used in the paper. For example, the face reduction takes the large-dimension bound as a hypothesis. Checking that reduction leaves the task of proving the hypothesis. Similarly, the formal calculation for candidate pairs uses estimates on the earlier sampling steps. Table~\ref{tab:verification} identifies these distinctions.

The formal development uses Lean~4.36.0 with Mathlib commit \texttt{fc4f59e577}. The exported proofs were checked independently by Nanoda~0.4.17. They contain no \texttt{sorry} placeholders and use only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The four new modules contain 27 theorems in total. This count excludes the companion results listed below.

\begin{table}[!htbp]
\centering
\small
\renewcommand{\arraystretch}{1.14}
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.39\textwidth} Y@{}}
\toprule
\textbf{Module or argument} & \textbf{Scope} \\
\midrule
\multicolumn{2}{@{}l}{\textit{New results checked by Lean and Nanoda}}\\[2pt]
\texttt{CubeTransfer.lean} (4) & Taking a face, deducing the universal bound from the bipartite hypothesis, and proving $T_{9011}<C<T_{9012}$.\\
\texttt{LateToEq14.lean} (12) & Shared neighbors and incidences, the moment expansion for the late stages, the kernel bounds, and the deduction of~\eqref{eq:pair_mass_14} from the sampling estimates.\\
\texttt{WeightedInjectionLLL.lean} (4) & The simultaneous induction and the local comparison under the hypotheses of Theorem~\ref{thm:A}.\\
\texttt{ShellPermutationLLL.lean} (7) & Injectivity, the Lu--Sz\'ekely inequality with constant one, and the expectation bound in Theorem~\ref{thm:B1}.\\
\midrule
\multicolumn{2}{@{}l}{\textit{Companion results checked by Lean and Nanoda}}\\[2pt]
\texttt{FiniteReduction.lean} & Finite bipartite reduction and bounds on the residual scales (\texttt{CubeResidual}).\\
\texttt{MomentMatrix} & Expansion of the centered moment and combination of the tail bounds in Section~\ref{sec:moment}.\\
\texttt{PairMass.finish} & The ordered-walk estimate and Hall's condition given~\eqref{eq:pair_mass_14} (Section~\ref{sec:walk}).\\
\midrule
\multicolumn{2}{@{}l}{\textit{Arguments in prose}}\\[2pt]
Sections~\ref{sec:tools}--\ref{sec:early}, \ref{sec:alloc}--\ref{sec:high}, and the initial part of Section~\ref{sec:low} & Local height and clock lemmas, early embeddings, patch allocation, the fixed point, high-gain cases, and initial resampling.\\
Theorem~\ref{thm:B1}, part~4 & Algorithmic consequence of commutative resampling~\cite{Ili18,AIK19}.\\
Theorem~\ref{thm:B2} and Proposition~\ref{prop:lower_wall} & Overflow coupling, lower bound, and tree transition. Exact rational Python calculations check individual examples.\\
\bottomrule
\end{tabularx}
\caption{Scope of verification. Numbers in parentheses count theorems in the four new modules. The full proof of Theorem~\ref{thm:bipartite_tail} has not been formalized.}\label{tab:verification}
\end{table}

\topic{Reproducibility}
The verification records include SHA-256 checksums. The counts of declarations checked in the exports of \texttt{CubeTransfer}, \texttt{MomentMatrix}, and \texttt{LateToEq14} were $5{,}702$, $21{,}404$, and $19{,}266$, respectively. These counts include dependencies. The typechecker rejected deliberately altered statements in tests of the new modules. The Python checks gave identical output under \texttt{python3 -I -B} and \texttt{python3 -I -O -B}. Such checks complement independent review of the mathematical arguments.

\subsection{Relation to earlier work}\label{app:prior_art}

Our proof follows the strategy of OpenAI~\cite{OAI26} for the conjecture of Burr and Erd\H{o}s~\cite{BE75}. Table~\ref{tab:prior_art} places the result alongside the earlier bounds of Conlon, Fox, and Sudakov~\cite{CFS16} and Tikhomirov~\cite{Tik24}. Xu~\cite{Xu26} gave the first Lean~4 formalization of the existential linear bound. The formal results here concern the explicit constant, the final matching argument, and the separate sampling results in Appendix~\ref{app:lll}.

For the sampling results, we searched arXiv by date, examined work by Iliopoulos, Kolmogorov, Lu, and Sz\'ekely through December 2026, read Iliopoulos~\cite{Ili18}, and searched the Lean~4 and Mathlib repositories. In the material reviewed, we found no earlier version of the two shell constructions at $\Lambda=\Theta(1)$. The sparse result refines the finite threshold in the product-space approach~\cite{EL75,HSS11}.

\section*{Authorship, AI-Agent Role, and Reproducibility Disclosure}

Josh Roberts set the research direction and verification criteria, directed the review of the arguments, evaluated competing constructions, and takes responsibility for the manuscript. Autonomous AI research agents developed proof strategies, carried out Lean formalizations and exact rational calculations, searched the literature, reviewed intermediate arguments, and prepared the initial \LaTeX{} draft.

The review excluded proposed constants for which the arguments for finding patches or controlling correlations between stars failed. It also corrected an earlier comparison of the final constant with $T_{9011}$. Since $C=T_{6010}T_{9011}$, it exceeds $T_{9011}$, as recorded in~\eqref{eq:tower_enclosure} and in \texttt{proposed\_bound\_face\_lt}. The notation $P_f$ in Section~\ref{sec:high} refers to the value in~\eqref{eq:moment_consts}.
\clearpage
\begingroup
\raggedright
\pdfbookmark[1]{References}{bibliography}
\begingroup
\renewcommand{\refname}{References}

\endgroup
\endgroup
\end{document}